\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage{enumitem,xcolor,fancyhdr}
\usepackage[bookmarksnumbered=true,breaklinks=true]{hyperref}
\definecolor{navy}{RGB}{24,56,78}
\definecolor{sea}{RGB}{0,92,95}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=sea,urlcolor=sea,
pdfauthor={Dorofeev Ivan},pdftitle={Odd components of the Kontsevich integral of the knot 8-17},
pdfsubject={Finite-type invariants, orientation reversal and Jacobi diagrams}}
\setlist{itemsep=2.3pt,topsep=5pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\projectlink}{\url{https://github.com/qft98romanov-hash/knot-8_17}}
\newcommand{\snapshotlink}{\href{https://github.com/qft98romanov-hash/knot-8_17/tree/6ceaf332859bbafb6557556501f2c9e1f4eba51e/kontsevich-8-17}{\texttt{6ceaf332859b}, directory \texttt{kontsevich-8-17}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{navy} Odd components of the Kontsevich integral\\[4pt] of the knot \(\boldsymbol{8_{17}}\)\par}
\vspace{12pt}
{\large Dorofeev Ivan\par}
\vspace{4pt}
\href{mailto:qft98romanov@gmail.com}{\texttt{qft98romanov@gmail.com}}\\[3pt]
{\small\projectlink}
\end{center}
\begin{abstract}
The completeness problem for Vassiliev invariants includes the question
of whether a rational finite-type invariant can distinguish a knot from
its reverse. We study the non-invertible knot \(8_{17}\), whose reverse is
isotopic to its mirror image. For this knot orientation detection is
equivalent to nonvanishing of some odd-degree component of the
Kontsevich integral. We give a computer-assisted argument for the
vanishing of the full components in degrees \(13,15,17\) and \(19\).
The calculation concerns connected Jacobi diagrams with an odd number
of legs and gives orientation insensitivity through degree \(19\) for
all knots and through degree \(20\) for negatively amphichiral knots.
A separate computation, with no bound on the number of legs, proves
odd-leg vanishing through eight loops and reduces the nine-loop case
to five trivalent graphs. We also obtain a four-loop result for two
commuting colors. Finally, we show that a single nonzero odd component
for \(8_{17}\) would force every subsequent odd component to be nonzero.
The existence of such a component remains open.

\end{abstract}
\normalsize
\vspace{4pt}
\begingroup\small\tableofcontents\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

Taken together, rational Vassiliev invariants determine both the Conway and
the Jones polynomials of a knot \cite[Sec.~3.6]{CDM}. Whether they determine
the knot itself remains open. Given two distinct oriented knot types in
\(S^3\), must some rational Vassiliev invariant distinguish them? We refer
to this separation problem as the \emph{completeness problem}.

Recall that a knot invariant \(v\) with values in \(\mathbb Q\) extends to
singular knots with transverse double points by the rule
\[
  v(K_{\times})=v(K_+)-v(K_-),
\]
where \(K_+\) and \(K_-\) are the positive and negative resolutions of a
chosen double point. We call \(v\) a \emph{Vassiliev invariant} (or
\emph{finite-type invariant}) of degree at most \(d\) if its extension
vanishes on every singular knot with more than \(d\) double points.

Write \(rK\) for the knot obtained by reversing the orientation of \(K\)
and \(mK\) for its mirror image. A knot is \emph{non-invertible} if
\(K\) and \(rK\) are distinct as oriented knots. Completeness would
require finite-type invariants to distinguish every non-invertible
knot from its reverse. Even the following question remains open
\cite{CD,Kuperberg}.
\begin{quote}
\itshape Can a rational finite-type invariant distinguish an oriented knot
from its reverse?
\end{quote}

We study this question for \(K=8_{17}\), the only non-invertible knot
with at most eight crossings, up to mirror image and reversal
\cite{CDM,Kawauchi,KirkLivingston}.
Kauffman singled out this knot in his discussion of orientation detection
by Vassiliev invariants \cite[Sec.~3.4]{Kauffman}.
The key to our approach is that \(8_{17}\) is also
\emph{negatively amphichiral}, meaning that its reverse is isotopic
to its mirror image. Thus
\[
  K\not\simeq rK,\qquad rK\simeq mK .
\]

Let \(Z(K)=\sum_{d\geq 0} Z_d(K)\) be the group-like Kontsevich
integral of \(K\) with zero framing. Here \(Z_d(K)\) lies in the
degree-\(d\) part of the rational algebra of diagrams on an oriented
circle. By universality,
every rational finite-type invariant of degree at most \(d\) factors
through the truncation \(Z_{\leq d}\) by a linear functional
\cite{CD,Kontsevich}. Mirror reflection acts in degree \(d\) by
multiplication by \((-1)^d\) \cite[Sec.~4.4]{CD}. Consequently, for
\(K=8_{17}\),
\begin{equation}\label{eq:orientation-difference}
  Z(K)-Z(rK)=Z(K)-Z(mK)
   =2\sum_{j\geq 0} Z_{2j+1}(K).
\end{equation}
Thus a single nonzero odd-degree component would yield a finite-type
invariant distinguishing the two orientations. Conversely, if all these
components vanished, \(K\) and \(rK\) would form a counterexample to
completeness for oriented knots.

Stoimenow used the standard alternating diagram of \(8_{17}\) to show
that finite-type invariants of degree at most \(7\) cannot distinguish
its two orientations
\cite[Example~5.1]{Stoimenow}. A stronger bound follows from an earlier
general result of Kneissler \cite[Corollary~2.5]{Kneissler}, who proved
that every rational Vassiliev invariant of degree at most \(12\) is
insensitive to orientation reversal. For \(K=8_{17}\), combining this
theorem with \eqref{eq:orientation-difference} gives
\[
   Z_1(K)=Z_3(K)=Z_5(K)=Z_7(K)=Z_9(K)=Z_{11}(K)=0 .
\]
In this paper we extend the calculation to the next four odd degrees.
Our computer-assisted argument in the rational diagram algebra gives
\begin{equation}\label{eq:four-degrees}
   Z_{13}(8_{17})=Z_{15}(8_{17})=Z_{17}(8_{17})=Z_{19}(8_{17})=0 .
\end{equation}
Since the even-degree components agree by \eqref{eq:orientation-difference},
no rational finite-type invariant of degree at most \(20\) distinguishes
these two orientations.

Our proof works in spaces of \emph{Jacobi diagrams}. A Jacobi diagram
is a graph with univalent and
trivalent vertices and a cyclic ordering of the incident half-edges at
each trivalent vertex. Its univalent vertices are called \emph{legs}.
Let \(\mathcal P_{g,u}\) denote the rational vector space of connected
Jacobi diagrams of loop number (first Betti number) \(g\) with \(u\) indistinguishable
legs, modulo antisymmetry (AS) and the Jacobi relation (IHX). The degree
is half the total number of vertices, so \(d=g+u-1\). Under
Poincar\'e--Birkhoff--Witt symmetrization, orientation reversal acts by
\((-1)^u\) \cite{CDM,Kuperberg}. Thus the
parity of the number of legs governs orientation reversal for arbitrary
knots, whereas the parity of the degree enters
\eqref{eq:orientation-difference} through the special symmetry of
\(8_{17}\).

The calculation underlying \eqref{eq:four-degrees}
shows that \(\mathcal P_{g,u}=0\) whenever \(u\) is odd and
\(g+u-1\leq 19\). It follows that all rational finite-type invariants
of degree at most \(19\) are insensitive to orientation reversal on
\emph{every} knot. For every negatively amphichiral knot, the bound
improves to \(20\) by the same symmetry argument as for \(8_{17}\).

We also fix the loop number and allow the degree to vary without bound.
Moskovich and Ohtsuki proved that \(\mathcal P_{3,u}=0\) for odd \(u\)
\cite[Theorem~3.1]{MO}. Kuperberg established vanishing through four
loops and proved a two-color version at three loops
\cite{Kuperberg}. Using the cohomological
description of leg placements \cite{Kuperberg,Marche}, we derive
polynomial identities that apply simultaneously to all odd numbers of
legs. Our computer-assisted argument gives
\[
  \mathcal P_{g,u}=0 \qquad (0\leq g\leq 8,\quad u\ \text{odd}).
\]
We also establish vanishing at four loops for two commuting colors with
an odd total number of legs. At nine loops, we show that attaching legs to
five explicit trivalent graphs suffices to span \(\mathcal P_{9,u}\) for
every odd \(u\).

Suppose \(d_*\) is the smallest odd degree with \(Z_{d_*}(8_{17})\ne 0\).
Since every splitting of \(d_*\) into two positive integers has a smaller
odd summand, group-likeness forces \(Z_{d_*}(8_{17})\) to be primitive.
It must therefore have a nonzero projection to some \(\mathcal P_{g,u}\)
with \(u\) odd. The identity \(d_*=g+u-1\) then forces \(g\) to be odd
as well. Our bounds give \(d_*\geq 21\) and \(g\geq 9\). At degree \(21\)
the lowest possible loop number thus leads to \(\mathcal P_{9,13}\).
Whether any odd-degree component of \(Z(8_{17})\) is nonzero remains open.
The calculation replaces the direct expansion of an associator by a
vanishing problem in finite-dimensional diagram spaces. Sections~\ref{sec:finite}--\ref{sec:coverage}
use a filtration by ladders. Section~\ref{sec:cores} uses a different
grading and exact polynomial identities. Sections~\ref{sec:colour}
and~\ref{sec:nine} describe the two-color extension and the nine-loop
reduction. We then derive restrictions on a minimal nonvanishing family
and return to the knot itself. Section~\ref{sec:evidence} locates the
computational evidence in the public repository. An appendix examines a
restricted three-braid invariant and the obstruction to using it as an
ordinary invariant of the same degree.

\section{From knot reversal to a calculation with graphs}\label{sec:parity}
\subsection{The geometric input}
Let \(a=\sigma_1,\ b=\sigma_2\) in the three-strand braid group.
Using the braid representative from \cite{Atlas}, orient the strands
downward and take the closure of
\[
 \beta=a^{-2}ba^{-1}ba^{-1}b^2 .
\]
Its permutation is a three-cycle. There are four positive and four
negative crossings, so the diagram has writhe zero.
A half-turn about a horizontal axis in the plane of the diagram reverses
the vertical direction and exchanges over and under. On restoring the
downward orientation, this gives the reverse word, with the original
exponents, representing \(rK\). Reflection in the plane of the diagram
negates the exponents and represents \(mK\). Write \(c=aba=bab\).
The braid relation gives \(ca=bc\) and \(cb=ac\). Therefore
\[
 c\,m(\beta)c^{-1}
 =b^2a^{-1}ba^{-1}ba^{-2}
 =\operatorname{rev}(\beta).
\]
Conjugate braids have isotopic oriented closures. This proves the
symmetry used in \eqref{eq:orientation-difference} with all choices of
orientation made explicit.
\begin{figure}[htbp]
\centering
\includegraphics[width=.90\linewidth]{figures/braid.pdf}
\caption{Read from top to bottom and close each bottom endpoint to the
corresponding top endpoint. Teal overpasses are positive and rust
overpasses are negative. Interchanging the generator indices in
the third word gives the second word.}\label{fig:braid}
\end{figure}

\subsection{Normalization, coproduct and logarithm}
We work over \(\mathbb Q\) with the zero-framed value of the
group-like Kontsevich integral. We retain the usual wheels value on
the unknot \cite{CD,Marche}. Let \(\mathcal A(S^1)\) be the algebra of
diagrams on an oriented circle modulo AS, IHX and STU, completed by
degree. Throughout, components of the dashed graph must meet the
skeleton. A vertex orientation is a cyclic order at a trivalent
vertex. Reversing this order changes the sign (AS). The Jacobi
identity replaces a four-ended piece by a signed sum of two other
resolutions (IHX). On the skeleton, STU identifies the difference of
the two attachment orders with their bracket.

Write \(\mathcal B\) for the corresponding completed space of diagrams
without a skeleton, with indistinguishable legs, modulo AS and IHX.
Every connected component has a leg. Its product \(\sqcup\) is disjoint
union. The symmetrization map
\(\chi:\mathcal B\to\mathcal A(S^1)\) averages the attachments of
\(u\) legs over their \(u!\) linear orders at a cut on the circle.
The diagrammatic PBW theorem makes this map a graded coalgebra
isomorphism \cite{CDM}. The coproduct splits the set of connected
components in all ways, with multiplicities. We only use the
coalgebra assertion about \(\chi\).

Define
\[
 B(K)=\chi^{-1}Z(K),\qquad
 L(K)=\log_{\sqcup} B(K)
 =\sum_{j\geq1}\frac{(-1)^{j-1}}{j}\bigl(B(K)-1\bigr)^{\sqcup j}.
\]
All series are well defined degree by degree. Group-likeness gives
\[
 \Delta L=\log_{\sqcup}\big((B\otimes1)(1\otimes B)\big)
          =L\otimes1+1\otimes L.
\]
AS and IHX act within connected components. Thus \(\mathcal B\) is the
completed symmetric algebra on its connected part. Its primitives in
characteristic zero are exactly the connected classes. We write
\(L_{g,u}\) for the projection of \(L\) to \(\mathcal P_{g,u}\).
For a connected diagram with \(t\) trivalent vertices, \(u\) univalent
vertices and \(e\) edges we have
\[
 2e=3t+u,\quad g=e-t-u+1,\quad
 d=\frac{t+u}{2}=g+u-1,\qquad t=2d-u .
\]

\begin{lemma}\label{lem:parity}
If \(rK\simeq mK\), then \(L_{g,u}(K)=0\) for every even \(g\).
For an arbitrary knot, the difference between the two orientations
through degree \(D\) vanishes if and only if
\(L_{g,u}(K)=0\) for all odd \(u\) with \(g+u-1\leq D\).
\end{lemma}
\begin{proof}
Reversal reverses the order of attachment and contributes one minus
sign per leg. The order reversal permutes the terms of the PBW average,
leaving the scalar \((-1)^u\). Reflection acts by \((-1)^d\).
Both operators preserve \(\sqcup\) and commute with its logarithm.
For a negatively amphichiral knot,
\[
 (-1)^u L_{g,u}(K)=(-1)^{g+u-1}L_{g,u}(K).
\]
The two signs differ precisely for even \(g\).
For the second assertion, \(\log_{\sqcup}\) and
\(\exp_{\sqcup}\) are inverse maps after truncation at \(D\).
Equality of the logarithms is precisely the vanishing of the
\(-1\)-eigenspace of reversal in that truncation.
\end{proof}

\subsection{The finite statement and its consequences}
\begin{theorem}[Computer-assisted degree bound]\label{thm:degree}
For \(u\geq1\) odd and \(g+u-1\leq19\),
\(\mathcal P_{g,u}=0\).
\end{theorem}

For \(u=1\) we use the one-leg identity
\cite[Sec.~5.6.3]{CDM}. The lemma cited there is slightly stronger. It
kills every diagram whose odd number of legs lies on one edge.
The one-leg case follows by suppressing the insertion vertex. If
that vertex has a loop, interchanging its ends already gives zero
by AS. The tree and
one-loop cases are also elementary, as explained in
Section~\ref{sec:cores}. For the remaining cases the proof occupies
Sections~\ref{sec:finite}--\ref{sec:coverage}. In particular it uses
both degree parities even though only odd degrees occur in
\eqref{eq:orientation-difference}.

\begin{corollary}\label{cor:knot}
Every rational finite-type invariant of degree at most \(19\) agrees on
a knot and its reverse. If \(rK\simeq mK\), the same holds through
degree \(20\), and \(Z_d(K)=0\) for \(d=1,3,\ldots,19\).
\end{corollary}
\begin{proof}
Theorem~\ref{thm:degree} and Lemma~\ref{lem:parity} imply equality
through degree \(19\). For \(rK\simeq mK\), the odd components in
this range are their own negatives, and the even components in
\emph{every} degree agree. Universality gives the assertion about
invariants. Equivalently, if all smaller odd terms vanish, then
\[
 \chi^{-1} Z_d(K)
 =\bigl[\exp_{\sqcup} L(K)\bigr]_d
 =\sum_{g+u-1=d}L_{g,u}(K)\quad(d\text{ odd}).
\]
Indeed a product with at least two positive-degree factors and odd
total degree contains a smaller odd-degree factor. Thus the
calculation eliminates the full element, including all possible
disconnected contributions.
\end{proof}

\section{A finite calculation in the degree grading}\label{sec:finite}

We first describe the algebraic problem solved by the degree tables. Write
\[
  B_d^u=\mathcal P_{d-u+1,u}.
\]
In this section \(u\geq3\) is odd. The induction begins with \(B_d^u=0\)
for \(d\leq12\), by the rank calculation in
\cite[proof of Corollary~2.5 and Sec.~2.2]{Kneissler}. We need the
statement about connected diagrams here. In particular we use it in
\emph{both} parities of \(d\).

\subsection{The filtration and its common source}

Let \(\Lambda_0\) be the subalgebra generated by the elements \(x_i\)
in Vogel's algebra of alternating three-legged diagrams, with degree
given by the increase in degree on insertion at a trivalent vertex.
Insertion preserves the number of external legs. In Kneissler's
notation the first quotient is
\begin{equation}\label{eq:finite-vogel}
  \widehat B_d^u=B_d^u\bigg/
       \sum_{i>0}(\Lambda_0)_i B_{d-i}^u .
\end{equation}
See \cite[Definition~0.1 and the proof of Theorem~2]{Ladders}.
If the induction hypothesis holds at every smaller degree for this
\(u\), the map to \(\widehat B_d^u\) is an isomorphism. This observation
allows us to work throughout one step with the additional relations
in the quotient.

An \(i\)-rung ladder consists of two rails with \(i\geq2\) consecutive
rungs and four outgoing ends. Write \(n_i\) for the number of maximal
\(i\)-rung ladders, with maximality taken under inclusion. Removing two
rungs from a ladder of length at least four removes a \emph{free
square}. The three filtration indices are
\[
 f=\sum_{i\geq2}n_i\left\lfloor\frac{i-2}{2}\right\rfloor,
 \qquad p=\sum_{j\geq1}n_{2j+1},\qquad q=\sum_{j\geq1}n_{2j}.
\]
We use the decreasing filtration of \(\widehat B_d^u\) spanned at
\((f,p,q)\) by diagrams with index lexicographically at least
\((f,p,q)\). Write \(G_{f,p,q}\widehat B_d^u\) for the quotient by the
next filtration term, with zero after the last term. Define
\[
 m=d-2f,\qquad h=p+q,\qquad v=m-p .
\]
An \(i\)-rung ladder uses \(2i\) trivalent vertices and contributes
\(i-1\) independent cycles. Its complete reduction has three rungs
for odd \(i\) and two for even \(i\). Counting vertices and cycles as
in \cite[Proposition~1.2]{Ladders} gives
\(4f+6p+4q\leq 2d-u\) and \(2f+2p+q\leq d-u+1\). Hence we enumerate
all triples satisfying
\begin{equation}\label{eq:finite-indices}
 \begin{gathered}
 f,p,q\in\mathbb Z_{\geq0},\qquad f>0\ \Longrightarrow\ h>0,\\
 6p+4q\leq2m-u,\qquad 2p+q\leq m-u+1 .
 \end{gathered}
\end{equation}

The Feynman graphs of \cite[Definition~1.5]{Ladders} are connected.
They have \(u\) legs, \(q\) unordered four-valent vertices and
\(p\) pairwise vertex-disjoint distinguished edges called
\emph{photons}. The endpoints of a photon are trivalent and unordered.
The remaining
\begin{equation}\label{eq:finite-N}
 N=2m-u-6p-4q=2v-u-4h
\end{equation}
trivalent vertices are called \emph{ordinary}, and each has a cyclic
order. We call an edge ordinary if it is not a photon. Write
\(C_{m,u,p,q}\) for the free rational vector space on the resulting
isomorphism classes.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.86\linewidth]{figures/rungs.pdf}
 \caption{Encoding the completely reduced ladders. To reconstruct a
 diagram, read the arrows backwards and distribute the \(f\) free squares
 among the ladders. The pairing at the ends of the photon is retained.}
 \label{fig:finite-rungs}
\end{figure}

By the square-tunnelling identity \cite[Theorem~0]{Ladders} the choice
of ladder on which to restore a free square does not change the class.
For every admissible \(f\), Kneissler's theorem
\cite[Theorem~1]{Ladders} gives a surjection
\begin{equation}\label{eq:finite-surjection}
 \phi_f:C_{m,u,p,q}\longrightarrow
      G_{f,p,q}\widehat B_{m+2f}^u .
\end{equation}
Let \(R\) be the subspace generated by the relations of that theorem.
The point is that \(R\subseteq\ker\phi_f\) for \emph{every} admissible
\(f\). If a calculation gives \(C_{m,u,p,q}/R=0\), its result can be
used at any occurrence of that same quadruple in the tables. This
uses no identification of the kernels in
\cite[Conjecture~1.4]{Ladders}. For instance, the row
\((d,u,f,p,q)=(13,3,1,1,0)\) and the row \((15,3,2,1,0)\)
both use \((m,u,p,q)=(11,3,1,0)\). Merely knowing that the original
space \(B_{11}^3\) vanishes would not prove the required common-source
calculation.

\subsection{The local relations in coordinates}

We spell out the conventions because treating photon endpoints as
ordinary trivalent vertices would change the signs. The identities
below can be applied inside any larger graph. Names on free half-edges
refer to attachment positions and need not give different colors to legs.

\paragraph{Ordinary trivalent vertices.}
Reversing the cyclic order multiplies the class by \(-1\) (AS).
Write \([a,b,k]\) for a vertex in the indicated order, with two copies
of \(k\) joined to form the internal edge. In these orders IHX reads
\begin{equation}\label{eq:finite-ihx}
 [a,b,k][k,c,e]+[b,c,k][k,a,e]+[c,a,k][k,b,e]=0.
\end{equation}
For an ordinary vertex with two legs, exchanging the legs acts as
\(-1\), so the entire diagram is zero. No such restriction is made
at a four-valent vertex.

\paragraph{Photons.}
Contracting a photon to a four-valent mark leaves a partition of the
four incident half-edges into two unordered pairs. If \(P_{ab|ce}\)
denotes the lift with the specified partition, LIHX reads
\[
 P_{ab|ce}+P_{bc|ae}+P_{ca|be}=0 .
\]
One may retain all three possibilities and a row, or eliminate
one by substitution. Section~\ref{sec:high} describes the compact
coordinates, including the treatment of repeated legs.

\paragraph{Four-term relations.}
Let \(T\) denote a four-valent vertex or a photon with its four
attachment positions and its pairing fixed. Insertion of a bracket
means adding an ordinary trivalent vertex with the indicated order.
Using the same order convention at each insertion, the two four-term
relations say that
\[
 \sum_{j=1}^4 T(z_1,\ldots,[y,z_j],\ldots,z_4)=0 .
\]
More generally, sum these identities and ordinary Jacobi identities
over a subgraph with \(b\) outgoing half-edges and no univalent
vertices inside. Each internal edge contributes twice with opposite
orders at the inserted vertex, so the two contributions cancel by AS.
Taking \(z_1=x\) gives
\begin{equation}\label{eq:finite-move}
 T([x,y],z_2,\ldots,z_b)
 =\sum_{j=2}^b T(x,z_2,\ldots,[y,z_j],\ldots,z_b).
\end{equation}
In the term indexed by \(j\), the old bracket position receives \(x\)
and the old \(z_j\) position receives the bracket. For a photon the
two pairs refer to these \emph{positions}. One must update the
incidence of the branches occupying them when the bracket moves.

\paragraph{Short cycles.}
We apply the forbidden configurations in \cite[Theorem~1]{Ladders}
to the expanded graph. In particular loops, double edges and
triangles give zero. The double-edge condition \(m>2\) holds throughout
the computation since \(u\geq3\) and \eqref{eq:finite-indices} gives
\(m\geq u\) for \(h>0\), while \(h=0\) implies \(m=d\geq13\).
In the direct enumeration we use two additional tests from the same list.
\begin{itemize}
 \item A four-cycle is discarded if it contains a photon edge or has
 at most one vertex that is not ordinary.
 \item A five-cycle is discarded if it has no four-valent vertex and
 every photon incident to one of its vertices is an edge of the cycle.
\end{itemize}
In the latter test the possibilities are zero, one or two photon
edges, all remaining vertices being ordinary. A chord between two
nonconsecutive vertices of either cycle already gives a triangle.
One must check the type of the cycle on expanding contracted marks.
The further consequences used on the contracted graphs are discussed
in Section~\ref{sec:high}.

\subsection{Enumeration before and after photon contraction}

The direct and contracted enumerations use different vertex counts.
The following descriptions also give ways to reproduce the input sets
without relying on their ordering in the programs.

\paragraph{Direct enumeration.}
Delete the \(u\) univalent vertices and their edges. The internal
graph is connected since no path between internal vertices can pass
through a univalent vertex. Its number of vertices and edges are
\[
 n=N+2p+q=2m-u-4p-3q,\qquad
 e=\frac{3n+q-u}{2}.
\]
The short-cycle tests permit us to generate simple triangle-free
graphs with maximum degree four. For each graph choose \(q\) vertices
to be four-valent, including all vertices already of degree four.
On the other vertices choose a matching of size \(p\) to be the
photons. Fill the missing valencies with legs and discard precisely
the assignments excluded by the local tests. Every surviving
Feynman graph is obtained by taking its actual internal graph, actual
four-valent vertices and actual photon matching. Conversely every
assignment has the prescribed number of legs by the formula for \(e\).
The cyclic orders can be chosen once because all other orders differ
by AS. An implementation is
\path{degrees/through19/many19/ladder.cpp}.

\paragraph{Contracted enumeration.}
Replace each photon and its endpoints by a mark as in
Figure~\ref{fig:finite-rungs}, retaining the pairing as separate data.
Together with the four-valent vertices this gives \(h\) marks. If
\(T\) is the induced graph on the \(N\) ordinary vertices and \(M\)
is the induced graph on the marks, the remaining unknown incidences
between these graphs form a binary matrix \(A\). Two incidences
between the same vertices would lift to a digon or a triangle.
The allowable row and column sums are
\[
  \sum_j A_{ij}\in
    \{2-\deg_T(i),3-\deg_T(i)\},\qquad
  \sum_i A_{ij}\leq4-\deg_M(j).
\]
The remaining valencies determine the legs. Require \(u\) legs in all
and a connected completion. Section~\ref{sec:high} gives the edge
bounds and the restrictions on \(T,M\) used by the generators.

When \(h=0\) the internal graph has \(2d-u\) vertices, exactly \(u\)
of degree two and the rest of degree three. Its girth is at least six.
For \(h=1\), Lemma~\ref{lem:cluster} allows the sole mark to carry
\(r\geq1\) direct legs. Hence its column in \(A\) has sum \(4-r\),
and \(T\) has \((3N-4-u)/2+r\) edges. At fixed \(v,u\), an unordered
mark in degree \(m=v\) and a paired mark in degree \(m=v+1\)
therefore have the same undecorated inputs. Their signed relations
still depend on the kind of mark. When \(h=2\), the connected marks
have one edge between them. For \(h=3\) the possible connected simple
patterns are a path and a triangle.

For the graph generation and canonical labelling we use the
\texttt{geng} and \texttt{nauty} programs \cite{Nauty}. A useful
distinction is that the direct generation imposes connectedness on
the entire internal graph, whereas \texttt{geng} applied to \(T\)
must allow disconnected graphs unless a separate spanning reduction
has been proved. A restriction on a partially generated graph is
valid for pruning only when no completion can evade the exclusion.
For example a forbidden ordinary cycle persists under addition of
vertices. Canonicalization removes duplicate labellings after the
incidence choices, or one may take orbit representatives for those
choices under the automorphisms of \(T\) and the permutations of
like marks.

\subsection{Signs, relabelling and movement of legs}

\paragraph{Signed representatives.}
A canonical labelling must preserve the types of vertices and both
types of edges. For example, subdivide every photon once by a new
vertex of a separate color. A color-preserving isomorphism of this
graph induces exactly the required isomorphism after suppressing these
new vertices. Explicit legs may also be omitted from the key when
their multiplicity is recoverable from the type and internal degree.
The single possible leg at an ordinary vertex then occupies a fixed
last slot. Permuting identical legs at an unordered vertex contributes
no sign.

Fix a total order on half-edges at each ordinary vertex, using the
induced cyclic order. If \(\sigma\) takes a labelled diagram \(D\) to
its canonical representative, define
\[
 \epsilon(\sigma,D)
   =\prod_{a\ {\rm ordinary}}\operatorname{sgn}(\sigma_a).
\]
Here \(\sigma_a\) sends the three slots at \(a\) to those at
\(\sigma(a)\), read in the respective local orders. For a composition
the local permutations compose at matching vertices. Multiplying
their signs shows that
\(\epsilon(\tau\sigma,D)=\epsilon(\tau,\sigma D)\epsilon(\sigma,D)\).
In particular the sign on the stabilizer is a character. A generator
of sign \(-1\) forces \(D=-D\), so this column may be removed.
If all stabilizer generators have positive sign, every choice of
canonicalizing map gives the same sign. This test on an individual
lift must preserve the photon partitions. A symmetry of the
contracted graph that changes a partition instead gives a relation
between coordinates.

In the edge-number convention define
\[
 \varepsilon(a,b,c)=(-1)^{
       \mathbf 1_{a>b}+\mathbf 1_{a>c}+\mathbf 1_{b>c}} .
\]
For the orders used in \eqref{eq:finite-ihx}, the first coefficient
in increasing edge order is
\(\varepsilon(a,b,k)\varepsilon(k,c,e)\). The other two follow by
cyclic permutation of \(a,b,c\). Each coefficient is then multiplied
by the sign of the map to its representative. For LIHX there is no
local sign because both photon endpoints are unordered. For a
four-term row with fixed incoming branch \(a\), operand \(b_j\)
and internal edge \(k\), the local factor is
\(\varepsilon(a,b_j,k)\) in every term. This convention accounts
for both signs printed in the planar versions of the four-term
relations in \cite[Theorem~1]{Ladders}.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{figures/move.pdf}
 \caption{IHX at a leg \(l\) with central edge \(k\). The left
 orders are \((d,c,k)\) and \((k,l,z)\). The right orders are
 obtained by replacing the letters in the same slots. The letter
 \(d\) in the figure denotes a branch.}
 \label{fig:finite-move}
\end{figure}

For example, substituting the tuple \((d,c,l,z)\) for \((a,b,c,e)\) in
\eqref{eq:finite-ihx} and reversing one cyclic order in each of the
last two terms gives Figure~\ref{fig:finite-move}. When the orders are
sorted by edge number, exchanging \(a\in\{d,c\}\) with \(l\) has sign
\[
 (-1)^{\displaystyle
    \sum_{w\in\{x,y\}}
    \#\{j\text{ incident to }w:
              \min(a,l)<j<\max(a,l)\}},
\]
where \(x,y\) are the endpoints of \(k\). Each intermediate slot is
crossed once at its vertex. The common edge occurs in both lists.
For example the coefficient of the exchange with \(d\) is
\[
 -\varepsilon(d,c,k)\varepsilon(k,l,z)
  \varepsilon(c,l,k)\varepsilon(k,d,z).
\]
The two descriptions agree for all \(5!\) orders of the edge names,
as checked in \path{degrees/through19/checks/verify_move.py}.

\begin{lemma}\label{lem:finite-tree}
Suppose the marked subgraph is connected. Contract it temporarily to
a root, delete legs and suppress the resulting ordinary degree-two
vertices. Regard each suppressed vertex as a leg placed on the
corresponding edge of the resulting multigraph. For any prescribed
spanning tree of this multigraph, diagrams with no legs on its edges
span, with the original legs directly on marks kept fixed.
\end{lemma}
\begin{proof}
Orient the tree away from the root. Process its edges in order of
increasing distance from the root. On an edge ending at an ordinary
vertex, move the leg nearest that vertex through it by
Figure~\ref{fig:finite-move}. In either term the leg has moved to
one of the two remaining branches. Such a branch is outside the tree
or goes to a child of the given vertex. No previously processed tree
edge receives a leg. On the current edge the number of legs drops by
one. After finitely many steps all tree edges are clear. Throughout
this operation the multigraph with placements forgotten stays fixed,
and the root is never used as a vertex through which a leg is moved.
\end{proof}

The implementations in \path{degrees/through19/nine/tree.hpp} and
\path{degrees/through19/eleven/forest.hpp} assign edge weights from
the rooted multigraph with placements forgotten. A tree is
\emph{clean} if each of its edges has no leg. It is sufficient to
enumerate diagrams admitting a clean minimum-weight tree. Indeed,
choose a minimum-weight tree first and apply
Lemma~\ref{lem:finite-tree}. In checking this condition, Kruskal's
algorithm breaks equal weights in favor of edges without legs. This
minimizes lexicographically the pair consisting of the total weight
and the number of tree edges bearing legs, as is seen by replacing
each integer weight \(w\) by \((1+|V|)w\) plus the leg indicator,
where \(V\) is the vertex set of the rooted multigraph. Collisions
in the weight function simply create ties. This argument proves a
spanning condition. It gives no individual zero relation for a
diagram failing that condition.

\subsection{Local elimination and modular rank certificates}

Consider the dual problem of assigning a rational value to every
diagram in the current quotient. Every relation yields a homogeneous
linear equation in these values. We use three operations.
\begin{enumerate}
\item Discard a diagram by a forbidden configuration or by a
negative stabilizer. If one term with nonzero coefficient remains in
a local equation, set its value to zero. Iterating this rule to a
specified depth is valid by induction on the depth. Repeated terms
are first collected with their signs.
\item Express a term using an already justified relation, substituting
the result in the current row. A term outside the chosen generators
can be omitted if a zero relation has been proved for it. In
particular, absence from an exhaustive list of survivors can be used
only inside the domain actually enumerated. Otherwise keep a separate
auxiliary column, reduce the term, or discard the entire row. Limits
on the search for reductions may reduce the number of accepted rows.
\item Reduce the remaining sparse rows over a prime field. In a row
with first nonzero entry \(a\) in a previously pivoted column, subtract
\(a\) times the stored row with leading entry one. Otherwise normalize
by \(a^{-1}\) and store a new pivot. Each subtraction advances the
first nonzero column, so the accepted pivot rows are independent.
\end{enumerate}

The solver \texttt{ladder9\_plus/compact.cpp} also performs exact
substitutions over \(\mathbb F_{101}\) before ordinary elimination.
It stores a coordinate as a multiple of a representative, with a
distinguished zero representative. A singleton \(aX=0\) with
\(a\neq0\) identifies its representative with zero. A two-term
equation \(aX+bY=0\) with \(ab\ne0\) replaces \(Y\) by
\(-ab^{-1}X\), inverting the factor if the direction is reversed.
The factors multiply along a chain of replacements. Terms with the
same representative must be combined before counting the nonzero
terms of a row. A class containing a primary coordinate retains a
primary representative until forced to zero. Repetition terminates
because each substitution reduces the number of free representatives.
If none of the remaining classes meets a primary coordinate, the
desired conclusion over the prime field has already been reached.

If the integer matrix of relations has \(s\) columns and the rank
modulo a prime \(\ell\) equals \(s\), some \(s\)-rowed minor is
nonzero modulo \(\ell\). Its integer determinant is nonzero and the
rational kernel is zero. This also applies after clearing denominators
prime to \(\ell\). For the computations with auxiliary columns one
needs the following additional argument.

\begin{lemma}\label{lem:finite-rank}
Let a finite-dimensional rational vector space be spanned by diagrams
\(D_1,\dots,D_s\). Suppose every additional diagram \(E_j\) in a
system of relations is a linear combination of the \(D_i\) over
\(\mathbb Z_{(\ell)}=\{a/b\in\mathbb Q:\ell\nmid b\}\).
Let \(A x+B y=0\) be relations on the respective diagram values,
with entries in \(\mathbb Z_{(\ell)}\). If over \(\mathbb F_\ell\)
\[
 \operatorname{rank}[B\ A]-\operatorname{rank} B=s ,
\]
then the rational vector space is zero.
\end{lemma}
\begin{proof}
The rank condition says that the map induced by \(A\) into the
cokernel of \(B\) is injective. Consequently every solution after
reduction has \(x=0\). Suppose a nonzero rational functional exists.
Choose among its nonzero values on the \(D_i\) one of least
\(\ell\)-adic valuation. Divide the functional by this value.
All primary values are now in \(\mathbb Z_{(\ell)}\), with one equal
to \(1\). The assumption on the \(E_j\) puts their values in the
same ring. Reducing the resulting solution modulo \(\ell\) contradicts
injectivity.
\end{proof}

Consider the nine-leg data in the first batch, specifically
\path{certificates/ladder9_plus/}. Moving brackets
to connect the marks and then to bring a leg to them uses integral
coefficients (Lemma~\ref{lem:cluster}). The local eliminations on
the resulting list use AS, ordinary hexagon symmetries, IHX and
four-term relations. An identical incoming leg can
repeat the source at a symmetric mark with the same sign. Collecting
the repetitions then requires division by at most four. The
substitutions for LIHX and the negative-stabilizer test likewise use
only units for \(\ell=101\). Thus the extra columns in this reduction
satisfy the localization hypothesis. In the elimination ordering with
auxiliary columns first, the number of pivots in the primary columns
is precisely the rank difference in Lemma~\ref{lem:finite-rank}.
Without the integrality hypothesis such a difference alone would
not prove the rational conclusion. For example,
\(x+\ell y=0\) forces \(x=0\) modulo \(\ell\) but permits
\(x=1,\ y=-1/\ell\) over \(\mathbb Q\).

For each degree, after the calculations in
Sections~\ref{sec:high} and~\ref{sec:coverage}, the conclusion to
draw from a zero upper bound on every common source in
\eqref{eq:finite-surjection} is immediate. Its target is zero.
Descending through the finite filtration now gives
\(\widehat B_d^u=0\), and \eqref{eq:finite-vogel} gives \(B_d^u=0\)
using the smaller degrees. This last induction is in increasing
degree and is separate from the order in which the graph programs run.

\section{Marked graphs, short cycles and large ladder counts}\label{sec:high}

The size of the census depends strongly on which diagrams are chosen
as generators. We give the reductions used in the contracted
enumerations. Some of the smaller runs use only a subset of them.
All equalities in this section are in the relevant filtration quotient,
with the additional cycle filtration specified below whenever it is used.
The names of directories below are relative to
\path{degrees/through19/} unless indicated otherwise.

\subsection{Forgetting and restoring the photon data}

Contract the photon edges, keeping the partition of the four incident
half-edges at each contraction into two unordered pairs. Call the resulting
vertices and the original symmetric four-valent vertices \emph{marks}.
There are \(h=p+q\) marks and \(2v-u-4h\) ordinary vertices, where
\(v=m-p\). A \emph{port} is a specified half-edge at a mark. A lift of
a graph with undecorated marks chooses the \(p\) photon marks and their
partitions. One census can serve several values of \(p\) at
fixed \(v,u,h\) provided every deletion before this choice is valid for
every lift in the run.

For a simple cycle of length \(k\) in the contracted graph, let \(c\)
count the photon marks at which its two ports belong to different
pairs. Its length on lifting is \(k+c\), with exactly \(c\) photon
edges traversed. The forbidden configurations of
\cite[Theorem~1]{Ladders} give the following tests.
\begin{itemize}
\item Loops and parallel edges disappear. A loop expands to a loop
or a digon. Parallel edges give a digon, a triangle or a square
traversing two photons.
\item A cycle through \(s\) marks with \(k+s\leq 5\) disappears.
For \(k=5\) this is the ordinary pentagon. For \(k=4\), the additional
possibilities are a square with one special vertex and a pentagon
traversing a photon. For \(k=3\), expansion gives a triangle, a square
traversing a photon or a pentagon traversing two photons.
\item A triangle consisting entirely of marks is excluded if \(c<2\).
In particular, when \(p\leq1\) every triangle of original marks is
excluded. With two or more photons the test can depend on their
partitions. The undecorated triangle must then be retained until its
lifts have been tested.
\end{itemize}
The last distinction affects both the count of allowed internal edges
and the relations on the lifted diagrams.

Number the ports \(0,1,2,3\) in increasing order of their neighbors,
with the legs last. Write \(P_i\) for the partition in which \(0\)
is paired with \(i\). A pair of ports \(a,b\) belongs to this partition
exactly when the bitwise exclusive-or of \(a,b\) equals \(i\).
The full calculation keeps all three \(P_i\) and imposes LIHX.
The compact calculation takes
\[
 P_1=-P_2-P_3.
\]
If the last two ports are indistinguishable legs, their transposition
gives \(P_2=P_3\) and \(P_1=-2P_2\). With at least three such legs the
three partitions coincide, so \(3P_1=0\). Thus a photon at the latter
mark contributes nothing over \(\mathbb Q\). For the selected photon
marks we take tensor products of these spanning lists. An automorphism
acts by its actual permutations of the ports, followed by these
substitutions. A forbidden lift gives a row after the same
substitutions, even when it uses a partition absent from the compact
list. No independence of the resulting columns is assumed.

There is a useful implementation detail in the 4T move. Suppose the
ordinary vertex \(w\) carrying a bracket meets port \(i\), and a
branch \(b\) originally at port \(j\) is exchanged with a branch \(a\)
at \(w\). The free branch \(a\) must occupy \(i\), and \(w\) must
now occupy \(j\). A mere update of the neighbors leaves \(w\) at
\(i\). The additional transposition in \texttt{swap\_arm} restores
the prescribed assignment. For example, with the partition
\(01\mid23\), moving from port \(0\) to port \(2\) now pairs \(a\)
with port \(1\) and \(w\) with port \(3\). There is no AS sign at
a mark. All signs at ordinary vertices must still be included.
See \path{many19/zeng.cpp} and \path{Odd_9_h3plus_m19/eng6.cpp}.

\subsection{A spanning set with a connected group of marks}

\begin{lemma}\label{lem:cluster}
Suppose \(h>0\) and \(u>0\). It suffices to generate diagrams in
which the graph induced by the marks is connected and at least one
leg meets a mark directly. The same assertion holds with additional
invariant tensors in place of marks whenever the transfers used in
the proof are allowed.
\end{lemma}
\begin{proof}
Sum the invariance identities at the vertices of a connected component
of the marks. Each internal edge contributes twice, with opposite
signs by AS at the inserted bracket. Thus the whole component satisfies
\eqref{eq:finite-move} on its external ports, with all internal edges
and photon partitions fixed.

Choose a shortest path between two distinct components. At its first
ordinary vertex write the bracket as \([x,y]\), up to sign, with
\(x\) pointing along the path. Transfer the action of \(y\) to each
other port of the first component. In every resulting term \(x\)
attaches directly to the first component and the remaining path
is shorter by one edge. Indeed the continuation of a shortest path
uses no other port of the first component. Edges already internal to
any marked component persist. Iterate until a new contact is made,
then repeat with fewer components. Once connected, use the same
argument on a shortest path from the marked group to a leg.
\end{proof}

The conditions in Lemma~\ref{lem:cluster} select generators.
A restriction to a spanning set and a zero relation have different
consequences. In particular, two separate spanning conditions may
only be imposed together when the second reduction preserves the first. A term of
a relation that loses a contact or the direct leg requires a new
reduction, an auxiliary coordinate or rejection of the relation.

For counting purposes allow \(H\) marks of total valency \(S\),
including any ordinary polygons subsequently replaced by tensors.
Let \(T\) be the subgraph induced by the remaining ordinary vertices.
Write \(n=|V(T)|\), \(e=|E(T)|\), \(t\) for the number of mark-to-mark
edges and \(r\) for the number of legs at marks. The number of
ordinary-to-mark edges is \(S-2t-r\), and \(u-r\) legs meet ordinary
vertices. Consequently
\begin{equation}\label{eq:mark-count}
 n=2v-u-S,\qquad
 e=\frac{3n-S-u}{2}+t+r,\qquad
 \delta:=3n-2e=S+u-2t-2r.
\end{equation}
For a connected group carrying a leg,
\(t\ge H-1\), \(r\ge1\), whence \(\delta\le S+u-2H\).
Initially \(H=h,\ S=4h\). In this case at most \(2h+1\)
ordinary-to-mark edges occur. Also \(t\le\binom h2\), improved to
\(t\le\lfloor h^2/4\rfloor\) when the marks are triangle-free.
For the latter bound, sum \(\deg i+\deg j\le h\) over marked edges
\(ij\), obtaining \(4t^2/h\le\sum_i(\deg i)^2\le ht\).

The program \texttt{geng} enumerates simple graphs \(T\) of maximum
degree three within the resulting edge bounds. Disconnected graphs
and isolated vertices are allowed unless further arguments exclude
them. At a vertex of degree \(a\), distribute \(3-a\) incidences
among distinct marks and at most one leg. Two legs there give zero
by AS. Complete the graph on the marks, fill their unused ports by
legs, and check valencies, total leg count and connectedness of the
whole graph. For two adjacent marks with no others present, an
isolated ordinary vertex would meet both, creating a forbidden
triangle. This explains the minimum degree one in those runs.

For marks whose types have yet to be assigned we can order identical
partial incidence columns by placing the next \(1\) before the next
\(0\). This only fixes names. Likewise, among sorted tuples of
neighbor masks one may keep a lexicographic maximum under verified
automorphisms of \(T\). Testing just a subset of automorphisms still
retains a maximum. Different polygon types have separate colors.

\subsection{Ordinary paths and the choice of a component topology}

\begin{lemma}\label{lem:normal}
For each tree component of \(T\) one may prescribe any two external
half-edges as terminals and use a path through all its vertices
between these terminals. For a component containing a cycle one may
use a Hamiltonian cycle with the remaining internal edges as chords.
These are spanning assertions for a fixed set of external half-edges.
\end{lemma}
\begin{proof}
Temporarily distinguish all external half-edges. In a tree follow
the unique path between the prescribed terminals. If a vertex lies
outside this path, apply IHX on the first edge of a branch leaving
the path. In each alternative the two directions of the old path
meet different endpoints of the resolved edge. Hence one more vertex
lies on the path. Induction proves the assertion, including the path
consisting of a single vertex. For a cyclic component cut all edges
outside a spanning tree and choose the two halves of one cut edge as
terminals. After the tree reduction, rejoin each pair. The selected
edge closes the path. Gluing is linear and preserves the relations.
\end{proof}

The \texttt{force} enumeration in \path{many19/} uses two legs as
terminals when possible, one leg and one marked incidence when there
is only one leg, and two marked incidences otherwise. The priority
among marked incidences is determined by their multiplicities on
the component and colors computed from the marked subgraph and
the external valencies. These quantities survive the path reduction.
Keeping ties avoids a dependence on vertex names.

An alternative implementation in \path{many19/topo.cpp} first reduces the set of
ordinary topologies. A cyclic component after Lemma~\ref{lem:normal}
has minimum degree two. For a component with \(k\) vertices and
\(k\) edges this leaves a cycle. For larger edge counts one enumerates
the connected topologies of minimum degree two, regarding every
unused half-edge as a formal external slot. Mark a topology as
generated if an IHX move has two alternatives already generated or
geometrically zero for every assignment of these slots. The external
slots are carried through the move, so the implication holds
simultaneously for all attachments. An unrecognized alternative
blocks this inference. When closure stops, select another topology
as a generator and continue. Induction on the marking order proves
the spanning assertion. The choice of the next generator affects the
size of the list only. The file \path{many19/topo.py} takes unordered
collections of these components, cycles and paths, with the required
total numbers of vertices and edges.

\subsection{The filtration by ordinary cycles}

Fix the earlier marks, their required contacts and the condition of a
direct leg on the designated group. Filter their span by the presence
of an ordinary cycle of length at most \(J\). Here and below an
ordinary cycle uses only ordinary vertices and edges. In the quotient
by the preceding span, adjacent external branches on a \(J\)-cycle
can be interchanged. Indeed, IHX on the edge between their positions
gives the difference of the two orders and a correction containing
a \((J-1)\)-cycle, with the old contacts and direct leg unchanged.
The cyclic orders are chosen consistently with traversal of the cycle.
Reflection reverses the order at all \(J\) vertices. By AS and the
permutation rule a class with \(J\) odd is its own negative.

For even \(J\) use the symmetric \(J\)-valent tensor obtained by
averaging over all orders of the exits. It is invariant by summing
IHX around the cycle and cancelling the internal terms. Its value
in the current quotient equals that of any one chosen order.
All lengths averaged here are less than \(101\), so this averaging
also makes sense over the local ring at \(101\). If a group of
earlier marks exists, transfer at the new tensor along a shortest
path to that group until at least one contact is made. The earlier
internal contacts and the leg already on the group remain intact.
When this is the first tensor, arrange a direct leg by the same
shortening argument.

For \(J=6\) the shorter ordinary cycles already vanish without contact
conditions. For \(J>6\) the preceding span can depend on the older
marks. The restricted computations use ordinary IHX and, when needed,
transfers at the newest tensor only. In particular we cannot drop a
term merely because its ordinary girth decreased after losing a
required earlier contact. Another valid procedure is to expand the
new tensor back into a genuine cycle in a chosen order, and prove
vanishing of that diagram using only unconditional relations. This
procedure is used in \path{five_19/expand.cpp} and
\path{five_19/expand2.cpp}.

Here are the additional local tests used in the enumeration.
\begin{enumerate}
\item On a symmetric polygon choose the two ports of a passage
adjacent. This replaces a passage through a marked polygon by one
additional edge. The test \(k+s\le5\) therefore still applies if
such a polygon counts once among the \(s\) marks. The special
triangle test for three original marks does not automatically
extend to triangles involving a polygon.
\item Let \(x,y\) be distinct neighbors of the new \(J\)-gon in the
remaining ordinary graph. Placing the corresponding exits next
to one another produces a cycle of length
\(\operatorname{dist}_T(x,y)+3\) whenever the distance is finite.
Hence \(\operatorname{dist}_T(x,y)\ge J-3\) in the current layer.
A chord or a repeated neighbor likewise produces a smaller cycle.
\item On an ordinary hexagon an exterior path of length at most four
with ordinary internal vertices joining distinct positions gives zero. Making the positions
consecutive produces an ordinary cycle of length at most five.
With one intervening mark use length at most three. On a
heptagon a purely ordinary exterior path of length at most three,
in girth at least six, must have length three and split the
heptagon into arcs of lengths three and four. The resulting three
paths of lengths \(3,3,4\) contain a hexagon with a forbidden
exterior path. These tests persist in every graph containing the
same subgraph and thus allow pruning during generation.
\item Suppose the endpoints of an ordinary three-edge path meet
the same mark \(X\). The four side branches may be permuted
because each transposition has an IHX correction with a square
through \(X\). Apply the preceding shortcut test to these four
positions. If a third neighbor of \(X\) is at ordinary distance
at most two from the path, move the corresponding exit to an
endpoint. This gives a cycle of length at most four through
\(X\). Similarly a direct exit to a mark adjacent to \(X\)
can be moved to the endpoint to give a forbidden triangle.
None of these moves permutes the paired ports of a photon.
\end{enumerate}

\subsection{Girth estimates and the exceptional octagon}

The following two bounds account for the ranges of polygon lengths.
For a graph of maximum degree three with \(n\) vertices, \(e\) edges
and \(\delta=3n-2e\), girth at least \(2s+2\) implies
\begin{equation}\label{eq:defect}
 \bigl(2(2^{s+1}-1)-n\bigr)e
 \ \leq\ \delta\sum_{i=0}^{s-1}2^{i+1}(2^{s-i}-1).
\end{equation}
Grow two non-backtracking trees to depth \(s\) from opposite ends of
each edge, avoiding the base edge. The girth assumption makes all
vertices in the two trees distinct. At depth \(i<s\), each missing
branch removes \(2^{s-i}-1\) potential vertices. Over all base edges
a vertex with positive deficiency occurs at depth \(i\) at most
\(2^{i+1}\) times. To see this, trace back to the base edge, with at
most two choices for the first step and each continuation. Summing
the losses gives \eqref{eq:defect}. In particular
\[
  (30-n)e\le34\delta\quad(s=3),\qquad
  (62-n)e\le98\delta\quad(s=4).
\]
For an average degree lower bound \(D\ge2\) we also use the irregular
Moore bound \cite[Theorem~1]{AHL}. Girth at least \(2s\) requires
\begin{equation}\label{eq:irreg-moore}
 n\ge2\sum_{i=0}^{s-1}(D-1)^i .
\end{equation}
Deleting vertices of degree zero or one does not decrease the average
degree in this range. A cycle remains since initially \(e\ge n>0\).
Thus the minimum-degree hypothesis can be imposed by passing to the
remaining core. After a contraction use
\(D=3-(S+u-2H)/n\) from \eqref{eq:mark-count} when it is at least
two. If this condition fails one must include acyclic possibilities
or give a separate bound.

For \(h=0\) the initial counts are \(N=2d-u,\ E=(3N-u)/2\).
For \(13\le d\le19\), \(u=3,5,7,9\), and also for \(d=18,19\),
\(u=11\), direct substitution gives \((62-N)E>98u\).
Thus there is an ordinary cycle of length at most nine. It suffices
to treat a hexagon and then an octagon modulo the preceding layers.

\begin{lemma}\label{lem:octagon}
In the indicated range with \(u\le9\), the octagon layer vanishes.
\end{lemma}
\begin{proof}
Assume that shorter cycles have already been treated. Let \(r\)
exits lead to the \(n=N-8\) vertices off the octagon, and let \(b\)
legs lie off it. There are no chords and the \(r\) attachment points
are pairwise at distance at least five in the exterior graph.
Consequently
\[
 b=u-8+r,\qquad \delta=r+b,\qquad e=(3n-\delta)/2.
\]
Write \(z\) for the number of these attachment points carrying a leg.
The radius-two balls at the \(r\) centres are disjoint. Each has
\(1+2+4=7\) vertices before defects. A leg at a centre removes
three, any other leg removes at most one. Hence
\[
 n\ge7r-b-2z.
\]
The \(z\) centres with legs have degree one and are mutually
nonadjacent. Delete them and apply \eqref{eq:defect} before and
after deletion. The following finite test specifies the entire
arithmetic check. For
\(\max(1,8-u)\le r\le8\) and \(0\le z\le\min(r,b)\),
retain only pairs satisfying
\[
 7r-b-2z\le n,\qquad
 (30-n+j)(e-j)\le34(\delta-j)\quad (j=0,z).
\]
For \(d=13,\ldots,18\) there are no pairs. For \(d=19\) only
\((u,r,z)=(9,4,1)\) remains, with \((n,e,\delta,b)=(21,27,9,5)\).
If the neighbor of the centre to be removed has degree two,
delete both vertices. This would require \(11\cdot25\le34\cdot7\).
Otherwise that neighbor has degree three. The ball bound is an
equality, so all four other legs occur in the first layers of the
other three balls. After deletion there are at least four distinct
edges between vertices of degree two, from the centres to these
first-layer vertices. For each orientation of such an edge the
depth-one count in \eqref{eq:defect} loses at least one occurrence,
since only one continuation to a base edge is available. The
depth-one weight is \(2^2-1=3\). The improved bound would require
\(10\cdot26\le34\cdot8-3\cdot8\), a contradiction.
\end{proof}

The function \texttt{initial} in \path{No_ladders_18_19/check.py}
implements the last two degrees. For \(u=11\) both initial lengths
are retained. In \path{No_ladders_18_19/eleven/check11.py} a first
polygon of length \(K\in\{6,8\}\) leaves \(N-K\) vertices with defect at
most \(u+K-2\). The second length starts at \(K\), since a shorter
ordinary cycle already belongs to an earlier first layer.
With two adjacent polygons the remaining edge count lies between
\((3n-K-J-u)/2+2\) and \((3n-K-J-u)/2+1+u\), subject also to
\(n\le2e\le3n\).

For \(d=18,19,\ u\le9\) a first hexagon \(X\) leaves only \(6,8\)
as possible second lengths by \eqref{eq:irreg-moore}. At
\(d=19,\ u=3\) the second octagon \(Y\) is impossible. Indeed if
\(l_X\ge1,l_Y\ge0\) legs meet the two adjacent polygons, then
\(a=5-l_X\) and \(b=7-l_Y\) exits go from them to the exterior.
There are \(p'=3-l_X-l_Y\) exterior legs. No \(Y\)-neighbor also
meets \(X\). The disjoint radius-two balls at the \(Y\)-neighbors
therefore require \(21\ge7b-a-3p'=35+4l_X-4l_Y\), impossible since
\(l_Y\le2\). When a third polygon is needed after two hexagons,
let \(n_0=N-12\) before choosing it. Its \(J\) exits can meet at
most \(n_0-J\) distinct remaining vertices, two earlier marks and
\(u-1\) legs. Thus \(J\le n_0-J+2+u-1\), in addition to the Moore
bound. The same port count applies when an earlier mark is a
contracted ladder, using its actual valency in \eqref{eq:mark-count}.

\paragraph{Reading the polygon ranges in the degree tables.}
For each additional polygon take the least integer \(s\ge3\)
for which the right-hand side of \eqref{eq:irreg-moore} exceeds
the available \(n\), and test even lengths through \(2s-2\).
A negative upper bound on the number of remaining edges excludes
the corresponding length. The following distinctions are useful
when interpreting \texttt{cells.csv} in different directories.
\begin{itemize}
\item In \path{one/}, \(17\le v\le19\), \(u=3,5,7,9\), start with
one valency-four mark and \(n=2v-u-4\). The first polygon is a
hexagon or an octagon. The octagon leaves no candidates. For the
hexagon there remain \(n'=2v-u-10\) vertices, with defect at most
\(u+6\). The column \texttt{Jlist} concerns the \emph{next} polygon.
For instance \(v=17,\ u=9\) gives \(n'=15\) and \(D=2\), so the
possible even lengths are \(6,8,10,12,14\).
\item In \path{two_three_19/} the corresponding column concerns
the first ordinary polygon after joining \(h=2,3\) marks. Here
\(n=2v-u-4h,\ \delta\le u+2h\). The lengths are \(6,8\), with
\(10\) also tested in some two-mark runs at \(u=9\).
For \(u=9,\ h=3,\ v=18,19\), \path{nine/} uses the same formula.
The upper lengths are respectively \(14\) and \(12\). At \(v=18\)
the only layers requiring signed systems are the hexagon and
octagon. For \(p=0\) the respective ranks are \(8\) and \(352\), and for
\(p=1\) they are \(76\) and \(3\,162\).
\item In \path{eleven/} a zero polygon index means that the
enumeration proceeds without a chosen polygon. At \(v=19,\ h=1\)
the hexagon layer has a further polygon with \(17\) ordinary
vertices available before its selection. A \(16\)-gon would leave
one ordinary vertex, with \(S=4+6+16,\ t\le3,\ r\le11\).
Equation~\eqref{eq:mark-count} gives \(e\le-3\).
Thus the further polygon lengths tested are \(6,8,10,12,14\).
\end{itemize}

\subsection{Local elimination and signed residual systems}

For a graph \(G\) define the depth-zero test to consist of the
geometric vanishings and the equal-leg AS test. At depth \(a+1\)
one may choose a relation with \(G\) as one term, provided all its
other terms pass a test of depth at most \(a\). This is an induction
on the depth. On an ordinary edge, fix one of the side branches at
one endpoint and exchange it in turn with the two side branches at
the other endpoint. At a mark, fix the acting branch of the bracket
and put its action on each other port in turn. Both choices of the
acting branch may be tried. Since each alternative must vanish
separately, this test is insensitive to their relative signs. For a
symmetric mark, identical occurrences of a leg in the transfer may
also reproduce the input. Their bracket slots are in the same cyclic
order, so their coefficients add to a positive multiplicity. For an
undecorated mark that may be a photon we make no such identification
without examining its pairing.

A further elimination pass uses a fixed set of surviving forms at
its start. For a term satisfying the exhaustive enumeration conditions,
absence from that set is evidence of an earlier elimination. For
instance, in the computations using a clean spanning tree one first
expresses the term by the tree moves of Section~\ref{sec:finite}.
All resulting terms must be accounted for. A failure to finish within
a prescribed depth leaves that test inconclusive. The same applies
when a required contact has been lost, unless one can restore it or
prove a local vanishing independently.

In a pass indexed by a relabeling-invariant integer code the absence
of a code excludes every corresponding form. A collision can thus
retain an extra form. To identify two actual columns one needs an
isomorphism with the prescribed vertex types, the induced port
permutations and the product of the signs at the ordinary vertices.
At the undecorated stage the comparison is instead of the entire
underlying colored graphs, retaining every lift at the next stage.
In the signed systems, rows with unaccounted external terms are
discarded unless such terms are kept as auxiliary variables with
the justification of Section~\ref{sec:finite}.

\paragraph{Example with four local steps.}
For \((d,u,p,q)=(17,7,0,3)\), equation~\eqref{eq:mark-count}
gives \(n=15\), \(\delta\le13\), so \(D\ge32/15\).
The right side of \eqref{eq:irreg-moore} at \(s=6\) is greater than
15. The cycle layers left are \(6,8,10\). The disjoint counts of
labeled candidates cleared at each successive depth are
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(J\)&Candidates&Depth 1&Depth 2&Depth 3&Depth 4\\
\midrule
6&592\,417&448\,386&134\,878&9\,119&34\\
8&308&238&68&2&0\\
10&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
The 34 residual inputs are in
\path{degrees/through17/seven/census34.txt}. For each of them
\texttt{deep.cpp} checks again that the first three levels fail and
that the fourth succeeds. Its zero-based recursion argument \(3\)
means four successive relation choices, the last followed by
geometric tests.

\paragraph{A tree sector that must be included.}
For \((m,u,p,q)=(19,5,0,5)\) the graph \(T\) has 13 vertices,
\(4\le t\le6\), and \(e=7+t+r\ge12\). The connected triangle-free
graphs on the five marks have six possible shapes. There are three
trees. With five edges the unique cycle is a pentagon or a square
with a pendant vertex. With six edges the graph is \(K_{2,3}\).
Indeed a vertex of degree at least three has independent neighbors.
Degree four would leave just four edges, and degree three forces
the last vertex to meet all three neighbors.

For the cyclic part of \(T\), consider \(J=6,8,10,12\). For each
of these six marked shapes use all nonempty contact sets of the
polygon up to automorphisms. The modules \path{five_19/poly.cpp}
and \path{five_19/polydepth.cpp} do the first reductions, followed
by expansion as above. If \(T\) is acyclic then \(e=12\) and it
is a single tree. The equation \(t+r=5\) forces \(t=4,r=1\).
Four legs meet the tree. Choose two of them as the terminals in
Lemma~\ref{lem:normal}. In this path sector the counts in
\path{five_19/cells.csv} go from \(1\,075\,771\) to \(584\,824\)
and then \(96\,275\) before the final signed calculation, which
has rank \(95\,993\) on \(95\,993\) columns modulo 101. When using
the already cleared cyclic sector for a term of this last calculation
one must retain the contact and leg conditions under which it was
eliminated.

\paragraph{A large set of lifts.}
For \((m,u,p,q)=(19,7,0,5)\), the initial \(19\,951\,991\) labeled
forms leave \(14\,961\,728\) after the first direct test. The next
six passes of \path{Seven19/lean.cpp} give
\[
 1\,909\,657,\quad127\,885,\quad3\,545,\quad589,\quad578,\quad578.
\]
There are 565 forms after removing duplicates. Further reduction
leaves 129 inputs to the signed stage, with 120 columns and rank
120 modulo 101. For comparison, a run using both types of marks at
\((m,u,p,q)=(18,3,1,4)\) starts the signed calculation with \(12\,907\)
undecorated inputs. There are \(5\cdot3\cdot12\,907=193\,605\)
lifts before exclusions and \(174\,321\) surviving columns, all
pivoted, as recorded in
\path{many19/coverage.csv}. Counts of undecorated graphs, labeled
forms and columns are therefore distinct quantities.

\subsection{Following one reduction to its last graph}\label{sec:last-graph}

For \((u,h)=(7,3)\), \(v\in\{18,19\}\), the three cases in
\path{Odd7_Three_18_19/} have at most one photon. The original marks
form a path. Before selecting a polygon the ordinary graph has
\(2v-19\) vertices and defect at most \(13\). Both values of \(v\)
violate \eqref{eq:irreg-moore} at \(s=6\) with
\(D=3-13/(2v-19)\). Thus \(J=6,8,10\) suffice. After contraction
the new tensor meets a nonempty subset of the three original marks,
giving \(3\le t\le5\). The number of ordinary edges is
\((3n-12-J-7)/2+t+r\) with \(1\le r\le7\), including at least one
leg on the original marks.

For \(J=10\) neither value of \(v\) leaves a candidate. For \(J=8\)
only \(v=18\) leaves candidates, of which 741 disappear at the first
step and 92 at the second. For \(J=6\), the census and successive
remaining counts are as follows. The last three columns identify
the depth parameters of the successive invocations of
\texttt{raw.cpp} in \texttt{check.py}.
\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
\(v\)&Initial&After local test&Distinct forms&3&9&10\\
\midrule
18&902\,417&142\,410&61\,980&5&0&---\\
19&8\,352\,769&1\,190\,601&730\,088&3\,570&6&0\\
\bottomrule
\end{tabular}
\end{center}

In the last run with \(v=19\) the last nonempty stage consists
of a single form. Its ordinary graph in \texttt{graph6} and the four
decimal neighbor masks in order are
\begin{center}
\verb|L??CAA_S@OB_@o 49153 73800 74496 49188|
\end{center}
Bit \(i\) of a mask means adjacency to vertex \(i\). Vertices \(0\)
through \(12\) are ordinary. The old marks \(13,14,15\) and the
contracted hexagon \(16\) have neighbor sets
\[
\begin{array}{ll}
 13:\{0,14,15\},&14:\{3,6,13,16\},\\
 15:\{8,9,13,16\},&16:\{2,5,14,15\}.
\end{array}
\]
Ordinary vertices \(1,4,7,10\) each carry one leg, vertex \(13\)
carries one and vertex \(16\) carries two.

\begin{figure}[htbp]
\centering
\includegraphics[width=.85\linewidth]{figures/last.pdf}
\caption{The last form for \(v=19,\ u=7,\ h=3,\ J=6\). The IHX
move uses the edge joining \(0\) to \(6\). The three original
marks have valency four and the hexagon has six exits.}
\label{fig:final-ihx}
\end{figure}

The two sets of side branches at the edge \(0\text{--}6\) in
Figure~\ref{fig:final-ihx} are \((8,13)\) and \((12,14)\). Exchanging
\(8\) with \(14\) produces the forbidden triangle on \(0,13,14\).
Exchanging \(8\) with \(12\) preserves the required contacts and leg placement
and admits a clean minimum spanning tree. To distinguish it from the
single remaining form, start with the vertex type and internal degree
and replace each color by the pair consisting of itself and the
sorted multiset of neighboring colors. After two iterations the
input uses 15 distinct colors and the second alternative uses 16.
They cannot be isomorphic. Thus the second alternative has already
been eliminated, and IHX kills the last form. The local computation
is in \path{Odd7_Three_18_19/last.py}. Its conclusion about the
second alternative uses the preceding complete census. The local
check alone establishes the triangle, tree condition and distinction
of the forms.

\section{Coverage and numerical certificates in degrees 13 to 19}\label{sec:coverage}

We give the index calculation, the numerical checks for representative
large systems, and a separate list of the computations with many legs.
These are three different counts. A filtration index specifies a graded
piece. A single reduced system may apply to several such pieces. Within
a system the numbers of labelled candidates, signed orbits and matrix
columns may all be different.

\subsection{Counting and matching the filtration indices}

Use the notation of Section~\ref{sec:finite}. The first batch treats
\(13\le d\le17\) and \(u=3,5,7,9\), and the second treats \(d=18,19\)
and \(u=3,5,7,9,11\). For fixed \(d,u\) put \(F=\lfloor(d-u)/2\rfloor\).
For \(0\le f\le F\), set \(m=d-2f\) and define
\[
 \begin{aligned}
 P(m,u)&=\min\left\{\left\lfloor\frac{2m-u}{6}\right\rfloor,
                         \left\lfloor\frac{m-u+1}{2}\right\rfloor\right\},
 \\
 Q(m,u,p)&=\min\left\{\left\lfloor\frac{2m-u-6p}{4}\right\rfloor,
                                      m-u+1-2p\right\}.
 \end{aligned}
\]
It follows from \eqref{eq:finite-indices} that the number of indices to
test is
\begin{equation}\label{eq:count-coverage}
 C(d,u)=
 \sum_{f=0}^{F}\left\{
   \sum_{p=0}^{P(d-2f,u)}\bigl(1+Q(d-2f,u,p)\bigr)
   -\mathbf 1_{\{f>0\}}\right\}.
\end{equation}
Indeed, for \(f>0\) the requirement \(p+q>0\) implies
\(1\le 2p+q\le m-u+1\), so \(m\ge u\). For \(f=0\) this also holds
in our range. For each fixed \(f,p\) one takes precisely the integers
\(0\le q\le Q(m,u,p)\), deleting \((p,q)=(0,0)\) once if \(f>0\).
For example, the \((19,11)\) count uses \(m=19,17,15,13,11\).
The last value of \(m\) allows only \((p,q)=(0,1)\).

\begin{center}
\begin{tabular}{r rrrrr rr}
\toprule
\(d\)&\(u=3\)&\(u=5\)&\(u=7\)&\(u=9\)&\(u=11\)&Total&New systems\\
\midrule
13&40&33&24&16&--&113&113\\
14&51&40&32&22&--&145&145\\
15&60&51&39&29&--&179&70\\
16&74&60&50&37&--&221&80\\
17&86&74&59&47&--&266&91\\
\midrule
18&103&86&73&57&43&362&145\\
19&118&103&85&70&52&428&166\\
\midrule
Total&532&447&362&278&95&1\,714&810\\
\bottomrule
\end{tabular}
\end{center}

A dash means that the core calculation below applies. A system is new
at \(d\) if its key \((m,u,p,q)\) has not occurred in a smaller degree
of the table. To check the last column, fix a key with \(p+q>0\).
Its admissible degrees within the batch for that \(u\) are the degrees
\(d\ge m\) of the same parity as \(m\). If \(p=q=0\) only \(d=m\)
is allowed. Thus in degrees 13 and 14 every key is new. For \(u\le9\)
and \(d\ge15\), an index with \(f>0\) already occurs at \(d-2\)
with \(f-1\). For \(u=11\) all keys in the second batch are new since
the two degrees have opposite parities.

The files \path{degrees/through17/coverage.csv} and
\path{degrees/through19/coverage19.csv} are ordered by
\((d,u,f,p,q)\). To audit the lists one can enumerate the nonnegative
triples in \([0,d]^3\) and retain those satisfying
\[
  4f+6p+4q\le 2d-u,\qquad
  2f+2p+q\le d-u+1,\qquad f=0\ \text{or}\ p+q>0.
\]
No larger coordinate is possible. Comparing the resulting ordered lists,
including the three derived columns \(m=d-2f\), \(v=m-p\) and \(h=p+q\),
tests for missing, repeated and extraneous indices. The first file has
924 rows with 499 distinct keys. The second has 790 distinct keys, of
which 479 occur in the first. In particular
\[
       924+790=1\,714,\qquad 499+(790-479)=810 .
\]
For example, the index \((19,3,1,1,0)\) in the second file refers to
line 668 of the first file, counting its header as line 1. That line is
\((17,3,0,1,0)\). Both give \(m=17\), \(v=16\), \(h=1\). It is the
validity of the same relations on the respective images of the graph
generators that justifies this reuse.

\subsection{Assignment of the reduced systems}

Grouping by \(h=p+q\) shows where the numerical work occurs. Each entry
in the following table counts distinct keys at their first occurrence.
\begin{center}
\small
\begin{tabular}{r rrrrr r rrrrr}
\toprule
&\multicolumn{5}{c}{Degrees 13--17}&&\multicolumn{5}{c}{Degrees 18--19}\\
\cmidrule{2-6}\cmidrule{8-12}
\(u\backslash h\)&0&1&2&3&\(\ge4\)&&0&1&2&3&\(\ge4\)\\
\midrule
3&5&27&33&34&64&&2&4&6&8&43\\
5&5&25&30&30&47&&2&4&6&8&37\\
7&5&21&27&26&33&&2&4&6&8&31\\
9&5&17&21&22&22&&2&4&6&8&25\\
11&--&--&--&--&--&&2&17&21&22&33\\
\midrule
Total&20&90&111&112&166&&10&33&45&54&169\\
\bottomrule
\end{tabular}
\end{center}
The last three columns of each CSV file specify a module, a file in
that module and a locator. The assignment below counts only the systems
used in the proof. Intermediate experiments in an archive can cover
additional systems. In the first column we omit the prefix
\path{certificates/} and the suffix \texttt{.zip} for archives in
\path{degrees/through17/}. The directory \texttt{high} is used directly.
The second column uses directory names relative to \path{degrees/through19/}.

\begin{center}
\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
First batch&Keys&Second batch&Keys\\
\midrule
\path{ladder_audit_817}&204&\path{No_ladders_18_19}&10\\
\path{degree16_17_shortcycles}&14&\path{one}&16\\
\path{high}&24&\path{two_three_19}&40\\
\path{many_ladder}&54&\path{five_19}&5\\
\path{quad_shortcycles}&2&\path{many19}&75\\
\path{polygon_reduction_817}&3&\path{Seven19}&36\\
\path{ladder_low7_817}&12&\path{Odd7_Three_18_19}&3\\
\path{ladder_high7_817}&5&\path{nine}&3\\
\path{high_79_817}&12&\path{Odd_9_h3plus_m19}&30\\
\path{Odd_7_h2plus_m17}&86&\path{eleven}&38\\
\path{ladder9_plus}&80&\path{u11_h3plus19}&55\\
\path{ladder_third_817}&3&&\\
\midrule
Total&499&Total&311\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Tracing individual rows through the calculation}

\paragraph{A local calculation in degree 15.}
For \((d,u,f,p,q)=(15,5,0,0,2)\) there are
\(2v-u-4h=17\) ordinary vertices. The file
\path{ladders/two15_5.log} in \path{ladder_audit_817.zip}
records \(59\,985\) ordinary graphs before filling the missing flags.
The number of labelled candidates after the initial tests and the
counts removed at successive depths of the local test are related by
\[
       2\,337\,175 = 2\,271\,372 +65\,761+42.
\]
The 42 candidates requiring depth three would have remained unresolved
had only two depths been tested. There is no matrix calculation left
in this row.

\paragraph{Two matrix calculations in degree 17.}
For \(u=7\), \(f=p=0\), \(q=4\), the file
\path{Odd_7_h2plus_m17.zip}, entry \path{cells.csv}, line 72,
records \(980\,777\) inputs and \(133\,719\) columns after the signed
identifications. All columns have pivots, with pivot product
\(61\bmod101\).
For \(u=9\), \(f=p=0\), \(q=3\), entry 66 in
\path{ladder9_plus.zip}, file \path{results.json}, gives the progression
\[
 3\,290\,778
 \ \longrightarrow\ 1\,963\,113
 \ \longrightarrow\ 1\,328\,264
 \ \longrightarrow\ 737\,814 .
\]
The first step removes \(1\,327\,665\) candidates by local relations.
One further elimination pass precedes signed identification. The last
number is the number of primary variables. The compact calculation introduces
\(59\,756\) outside variables. Its \(789\,253\) eliminations of
singletons and pairs leave no nonzero class containing a primary
variable. The residue \(1\) in this record is an empty product for the
unused final Gaussian stage. The justification for the conclusion is
the elimination together with the reduction of the auxiliary diagrams
in Section~\ref{sec:finite}. In general a rank difference after reduction
modulo a prime alone would not justify a bound over \(\mathbb Q\).

\paragraph{The two hexagons in degree 19.}
For \(u=11\) and \(f=p=q=0\) the polygon procedure of
Section~\ref{sec:high} uses the ordered length pairs
\[
 (8,12),\ (8,10),\ (8,8),\ (6,10),\ (6,8),\ (6,6).
\]
The first four leave no candidates, and the 11 candidates at
\((6,8)\) are removed in one step. At \((6,6)\) there are
\(38-11-12=15\) ordinary vertices. Of \(2\,040\,344\) candidates,
\(1\,278\,071\) are eliminated immediately. The remaining \(762\,273\)
give \(277\,554\) primary variables after symmetries.
The verifier \path{No_ladders_18_19/eleven/strict.cpp} collects
coefficients of identical outside terms and discards a row if an
outside coefficient remains. It encounters \(73\,042\) distinct outside
terms. These do not increase the number of columns to be pivoted.
The following values come from the corresponding \path{computed.log}
and the two files \path{eleven/presult19_2_6_0} and
\path{eleven/p103_19_2_6.json}. Here \(J\) denotes the length of the
additional polygon. Each entry in the two rightmost columns gives
the rank and the product of pivots before scaling.
\begin{center}
\begin{tabular}{rrrr rr}
\toprule
\(d\)&\(q\)&\(J\)&Columns&Modulo 101&Modulo 103\\
\midrule
18&0&6&14\,164&\(14\,164,\ 97\)&\(14\,164,\ 2\)\\
19&0&6&277\,554&\(277\,554,\ 40\)&\(277\,554,\ 91\)\\
19&2&6&118\,156&\(118\,156,\ 78\)&\(118\,156,\ 69\)\\
\bottomrule
\end{tabular}
\end{center}
All three rows have \(u=11,\ f=p=0\). The third has two ladders
and one additional polygon. Its \(J=8\) calculation has a further
173 columns and rank 173 modulo 101, and \(J=10\) has no columns.
Pivot products here and below refer to the order used in the programs.
They do not incorporate a change of sign for a permutation of the
selected rows or columns.

\paragraph{Two encodings of the same diagrams.}
At \(v=17,\ u=11,\ h=2\), the generator in \path{eleven/}
produces \(11\,888\) candidates and removes \(2\,045\) locally. The
same \(9\,843\) inputs are passed to two implementations. The first
uses two coordinates for the three pairings of four flags, imposing
the linear relation among the pairings. The second retains the two
ends of each photon explicitly. For each \((m,p,q)\) the entries
give ranks modulo 101, equal in each case to the corresponding number
of columns.
\begin{center}
\begin{tabular}{lrrr}
\toprule
\((m,p,q)\)&\((17,0,2)\)&\((18,1,1)\)&\((19,2,0)\)\\
\midrule
Pairing coordinates &7\,489&28\,263&26\,570\\
Explicit endpoints &7\,312&42\,457&61\,212\\
\bottomrule
\end{tabular}
\end{center}
For the first column \(d=19\) and \(f=1\), while the other two
columns have \(f=0\). The relevant comparison is the number of free
coordinates in each calculation. For the even-leg control
\((m,u,p,q)=(10,6,2,0)\) in \path{eleven/control.log},
the two methods instead give rank \(0\) on one column and rank \(2\)
on three columns. Both leave one free coordinate.

In a separate test, \path{checks/even_controls.csv} compares a direct
enumeration with three compressed implementations over 19 even-leg
systems. The difference between the number of columns and the rank
agrees in all four calculations. It equals one at the four keys
\[
 (10,6,2,0),\quad (11,8,1,1),\quad (12,8,2,0),\quad (13,8,2,1)
\]
and zero at the other 15. A positive residual is an upper bound and
does not by itself prove nonvanishing.

\paragraph{Larger systems.}
Three further examples all have \(m=d=19\). Each listed rank equals
the number of columns, and the last column is the pivot product.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Record&\((u,p,q)\)&Rows&Rank modulo 101&Product\\
\midrule
\path{many19/coverage.csv}&\((3,2,4)\)&11\,526\,447&6\,385\,280&74\\
\path{Odd_9_h3plus_m19/cells.csv}&\((9,0,4)\)&13\,326\,352&3\,130\,185&32\\
\path{u11_h3plus19/cells.csv}&\((11,0,3)\)&5\,358\,950&451\,800&12\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The remaining bidegrees and their full minors}
\label{subsec:manylegs}

For the first batch take odd \(u\ge11\) and for the second take odd
\(u\ge13\). The cases \(g=0,1\) follow from antisymmetry and wheel
reflection. Since \(g=d-u+1\), it remains to consider \(u\le d-1\).
There are precisely 17 such pairs \((d,u)\). All have \(g\le7\), so
Proposition~\ref{prop:fixedloops} is sufficient here. We also give the
degree-specific calculation, which avoids relying on the
arbitrary-leg elimination in that proposition.

Use the coordinates of Section~\ref{subsec:coremodel}. For a trivalent
core \(\Gamma\), write \(A_\gamma\) for the action of an automorphism
\(\gamma\) on edge coordinates and \(\varepsilon_\gamma\) for its
vertex sign. The dimension of the space of allowed local functionals
in degree \(u\) is
\[
 b_{\Gamma,u}=[t^u]\frac{1}{|\operatorname{Aut}\Gamma|}
 \sum_{\gamma\in\operatorname{Aut}\Gamma}
 \frac{\varepsilon_\gamma}{\det(I-tA_\gamma)} .
\]
Indeed, the signed average is a projector, and its trace is the average
of signed traces on the \(u\)-th symmetric power. Diagonalizing each
finite-order map over \(\mathbb C\) gives the displayed generating
function. A concrete spanning set consists of the orbit sums
\[
 R_{\Gamma,\alpha}(x)=
 \sum_{\gamma}\varepsilon_\gamma(xA_\gamma)^\alpha,
 \qquad |\alpha|=u .
\]
Summing over the full image of the signed action divides the orbit
sum by the order of the kernel. When given generators, first close
them under multiplication. Evaluate these sums at integer points. A nonzero minor of order
\(b_{\Gamma,u}\) modulo 101 selects a basis over \(\mathbb Q\).

For \(g\le4\) use all cores. For larger \(g\) first remove cores whose
local dimension is zero and choose a set of retained cores. Whenever
two terms of an IHX identity have already been expressed in these
coordinates and just one occurrence is unknown, invert the coordinate
change on that occurrence and substitute. The resulting expressions
must cover every core. The dimension count then uses the retained
cores only. Write the remaining identities as
\(\sum_i c_i W_{\Gamma_i}(xM_i)=0\), where \(W_\Gamma\) is the
unknown polynomial functional on a retained core. Each pair consisting
of such an identity and an integer point \(a\) gives the row
\[
 B_{(\mathrm{identity},a),(\Gamma,\alpha)}
       =\sum_{i:\,\Gamma_i=\Gamma} c_i\, R_{\Gamma,\alpha}(aM_i).
\]
A full-column minor of \(B\) suffices to kill all the functionals.
The choice of points affects the search for the minor. Its nonzero
determinant is an exact certificate once the rows have been specified.

The table gives the order \(b\) of each selected square matrix and its
determinant \(\delta\) modulo 101. The empty determinant is 1.
The data for \(d\le17\) are in \path{degrees/through17/loops/},
and those for \(d=18,19\) in \path{degrees/through19/loops19_u13plus/}.
\begin{center}
\begin{tabular}{rrr rr@{\qquad}rrr rr}
\toprule
\(d\)&\(g\)&\(u\)&\(b\)&\(\delta\)&
\(d\)&\(g\)&\(u\)&\(b\)&\(\delta\)\\
\midrule
13&3&11&2&18&17&5&13&530&98\\
14&2&13&0&1&17&7&11&3\,196&37\\
14&4&11&156&72&18&2&17&0&1\\
15&3&13&4&59&18&4&15&389&67\\
15&5&11&293&23&18&6&13&3\,780&8\\
16&2&15&0&1&19&3&17&8&36\\
16&4&13&255&78&19&5&15&889&38\\
16&6&11&1\,876&95&19&7&13&7\,152&20\\
17&3&15&6&82&&&&&\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The matrices for \(g=3\) at the endpoints.}
For clarity we record two complete small examples. Numbering from zero
in the files generated by \path{sm/run.sh}, the only contributing
cores are 1 and 3. Their upper triangular adjacency strings, including
the diagonal, are \texttt{0111011010} and \texttt{0111200202}.
At \(u=11\) the exponent triples are \((1,2,8)\) and \((1,3,7)\),
respectively. The evaluations at \((73,14,77)\) for IHX triple 0 and
\((24,37,36)\) for triple 17 yield
\[
 B=\begin{pmatrix}14&0\\0&59\end{pmatrix}\pmod{101},
 \qquad 14\cdot59\equiv18\pmod{101}.
\]
At \(u=17\), the two lists of exponent triples are
\[
\begin{array}{c|cccc}
1 &(1,2,14)&(1,4,12)&(1,5,11)&(1,6,10)\\
3 &(1,3,13)&(1,5,11)&(1,7,9)&(3,5,9)
\end{array}
\]
and the point lists, in row order, are
\[
\begin{array}{c|cccc}
0 &(92,16,34)&(54,92,96)&(100,59,30)&(14,78,59)\\
17&(44,94,21)&(71,94,11)&(64,47,39)&(91,6,96).
\end{array}
\]
The labels on the second array are the IHX triple indices. The
evaluation matrix is block diagonal modulo 101 with blocks
\[
 \begin{pmatrix}
 90&42&76&88\\48&4&34&32\\80&4&2&92\\94&24&47&53
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 74&14&74&56\\69&9&20&6\\8&12&3&49\\16&82&9&72
 \end{pmatrix}.
\]
Their determinants are \(69\) and \(62\) modulo 101, giving
\(69\cdot62\equiv36\pmod{101}\).

\paragraph{Arithmetic in the largest minors.}
For \(d=18,19\) and \(g=6,7\), the files \path{bf.py} and
\path{bf.c} implement blocked elimination modulo 101. With input
residues between 0 and 100 and inner products of length at most 160,
the accumulation before reduction is bounded by
\[
        100+160\cdot100^2=1\,600\,100<2^{24}.
\]
Thus ordinary IEEE binary32 multiplication and accumulation give exact
integers in this range. This requires a matrix multiplication routine
using the stated precision throughout. The code tracks row exchanges
and pivots for the determinant. The earlier binary64 calculation with
blocks of 32 satisfies a stronger bound.

\subsection{Scope of the finite computation}

The tables supply the finite inputs to the induction of
Section~\ref{sec:finite}. The tests for each reduced system give
zero on the successive filtration quotients. A finite filtration with
zero successive quotients has zero total space. The passage back from
the quotient by positive-degree multipliers uses the result at all
smaller degrees with the same leg count. Together with the core
calculations and the one-leg identity this gives, by increasing \(d\)
one unit at a time,
\[
       \mathcal P_{g,u}=0
       \qquad (u\ \text{odd},\quad g+u-1\le19).
\]
This proves Theorem~\ref{thm:degree} using the stated finite
computations. The index enumeration checks the scope of the computation. It cannot
check the generators, the signs of the implemented relations or the
rank calculations by itself. A reproduction from source must also
perform the enumerations and eliminations specified in the individual
modules. In particular, comparing a saved record with an entry in a
coverage file only verifies their agreement.

\section{Vanishing at fixed loop number}\label{sec:cores}

The finite calculation in this section has no cutoff on the number of legs.
We first pass from diagrams on a given trivalent graph to polynomials in
\(g\) variables, following the cohomological description of leg placements
\cite{Marche,Kuperberg}. The restrictions used below hold for odd homogeneous
polynomials of \emph{every} positive odd degree. The number of graphs and the
lengths of the lists of operations depend only on \(g\).

\begin{proposition}\label{prop:fixedloops}
For every odd \(u>0\) one has \(\mathcal P_{g,u}=0\) for \(0\leq g\leq8\).
\end{proposition}

The cases through four loops are included for comparison with
\cite{MO,Kuperberg}. The proof of Proposition~\ref{prop:fixedloops}
ends with the finite check in Section~\ref{subsec:corecheck}.
Section~\ref{subsec:coresnine} describes the additional steps used for
the partial result at nine loops.

\subsection{The map from cohomology to diagrams}\label{subsec:coremodel}

Two indistinguishable legs attached to the same trivalent vertex give
zero by antisymmetry. This disposes of a tree with more than two ends,
and the strut has two ends. For \(g=1\), any branching tree attached
to the cycle vanishes by the same argument, working from its outermost
branch. Reflection of the remaining wheel reverses the cyclic order
at each of its \(u\) vertices. The sign is \((-1)^u=-1\).

For \(g\geq2\), discard diagrams with a branching tree attached to their
cyclic part. In each remaining diagram remove the legs and suppress the
resulting vertices of valence two. The resulting \emph{core} \(\Gamma\)
is a connected trivalent multigraph, possibly with loops and parallel
edges. If \(n\) and \(m\) denote its numbers of vertices and edges, then
\(3n=2m\) and \(m-n+1=g\), whence
\[
n=2g-2,\qquad m=3g-3.
\]
Choose a cyclic order at each vertex and orient each edge temporarily.
At each new insertion vertex use the incoming half-edge, the leg and
the outgoing half-edge in that cyclic order. Reversing an edge \(e\)
negates its cochain \(e^*\) and reverses the cyclic order at every
insertion vertex on \(e\).

Map a degree-\(u\) monomial in edge cochains to the diagram obtained by
inserting the indicated legs. Repeated insertions on the same edge have
a unique order up to relabelling indistinguishable legs. At an old vertex,
place one new leg successively on the three incident half-edges directed
outwards, keeping all other insertions fixed further down their edges.
The sum of the three diagrams is zero by IHX. The corresponding sum of
edge cochains is the coboundary of the vertex indicator up to an overall
sign. The two incidences of a loop give opposite cochains. Multiplying
a coboundary by any monomial of degree \(u-1\) thus gives zero. This
constructs maps
\[
 V_\Gamma=H^1(\Gamma;\mathbb Q),\qquad
 \Phi_\Gamma\colon \operatorname{Sym}^u V_\Gamma
        \longrightarrow \mathcal P_{g,u}.
\]
Their images span by the construction of the cores and AS at the old
vertices.

Take \(\lambda\in\mathcal P_{g,u}^*\). For every core let
\begin{equation}\label{eq:dualcore}
 P_\Gamma(x)=\lambda\bigl(\Phi_\Gamma(x^u)\bigr),
 \qquad x\in V_\Gamma.
\end{equation}
This polynomial satisfies \(P_\Gamma(-x)=-P_\Gamma(x)\). Polarization
recovers the value of the functional on any insertion pattern, since
\[
 \lambda\bigl(\Phi_\Gamma(x_1\cdots x_u)\bigr)
   =\frac{1}{u!}[t_1\cdots t_u]\,
      P_\Gamma\left(\sum_{j=1}^u t_jx_j\right).
\]
Consequently the assignment \(\lambda\mapsto(P_\Gamma)_\Gamma\) is
injective. Any collection of necessary identities that forces every
\(P_\Gamma\) to vanish proves the proposition. This observation lets
us use selected relations without proving a presentation theorem for
their span.

\subsection{Coordinates, signs and the three resolutions}\label{subsec:coreihx}

Select a spanning tree. The classes of the directed edges outside it
(the chords) form an integral basis of \(H^1(\Gamma;\mathbb Z)\).
Indeed, adding a coboundary makes a cochain zero on the tree, and the
vertex potential achieving this is unique up to a constant. We use row
coordinates. Write \(v_f\) for the class of the edge cochain directed
outward from the half-edge \(f\), and \(\bar f\) for its mate. The
identities
\[
 v_{\bar f}=-v_f,\qquad
 \sum_{f\text{ at }a}v_f=0 \quad (a\in V(\Gamma))
\]
recover all classes from the chord classes by deleting leaves of the
tree. In these coordinates the entry in each column is \(0,1\) or
\(-1\), as is also seen by evaluating on the corresponding oriented
fundamental cycle.

Transport by a graph isomorphism gives a matrix \(M\in
\operatorname{GL}_g(\mathbb Z)\). Its \(i\)-th row is the class of
the image of the \(i\)-th source chord, expressed in the target basis.
The sign \(s\) is the product over the old vertices of the signs of
the local permutations of the three half-edges. Edge reversals at
insertion sites already enter \(M\). For an automorphism,
\begin{equation}\label{eq:coresign}
 P_\Gamma(xM)=sP_\Gamma(x).
\end{equation}
In particular, the matrices act on arguments, and compositions act in
the order in which the matrices are written.

For an edge with distinct endpoints, let \(\ell,r\) denote its half-edges.
Use the following cyclic orders at the two affected vertices.
\[
\begin{array}{c|cc}
  &\text{first vertex}&\text{second vertex}\\ \hline
 I &(a,b,\ell)&(c,d,r)\\
 H &(b,c,\ell)&(a,d,r)\\
 X &(c,a,\ell)&(b,d,r)
\end{array}
\]
The three terms of Jacobi have positive signs in this convention.
Choose a tree containing the central edge. Contracting that edge gives
a tree in the common four-valent contraction. Its inverse image, including
the central edge, is a tree in each resolution. Hence the same list of
oriented chords can be used in all three diagrams. Inserting legs only
on those chords leaves the central edge free, so applying IHX and
transporting each resolution to a chosen core gives
\begin{equation}\label{eq:coretriple}
 \sum_{\nu=1}^3s_\nu P_{i_\nu}(xM_\nu)=0
 \qquad (x\in\mathbb Q^g).
\end{equation}
Here \(i_\nu\) indexes the target core and \(s_\nu\) compares its
cyclic orders with those of the resolution. The formula allows
coincidences among the three indices.

\subsection{Certifying the graph list and the signed maps}\label{subsec:coreaudit}

The program \path{loops/verify/audit_large.cpp} checks the graph list
and the maps independently of the search for elimination steps. The
input for each core is the upper triangle of its adjacency matrix in
row order, with two on the diagonal for a loop. Vertices and edges
are indexed starting at zero. Edges occur in lexicographic order of
their endpoint pairs. Edge \(e\) has half-edges \(2e,2e+1\) in that
order. Increasing order of the three half-edge labels determines
the cyclic order at a vertex. Scan the edges in order, joining distinct
tree components whenever possible. For an IHX row, scan the specified
central edge first. A connected graph has exactly \(g\) rejected edges
in this procedure, and conversely this count certifies connectedness
for the given \(n,m\).

\paragraph{Counting all orbits.}
Partition \(3n\) distinct half-edges into \(n\) labelled triples.
Let \(A_n=(3n-1)!!\) count their pairings, \(A_0=1\), and let \(C_n\)
count connected pairings. Separating the component of the first triple
gives
\[
 C_n=A_n-\sum_{\substack{2\leq k<n\\ k\ \mathrm{even}}}
    \binom{n-1}{k-1} C_k A_{n-k}.
\]
The vertex and local permutations form a group of order \(n!\,6^n\).
For a core with \(\ell\) loops and off-diagonal multiplicities \(m_{ij}\),
let \(b_\Gamma\) be the number of vertex permutations preserving the
adjacency matrix. The order of the half-edge automorphism group is
\[
 a_\Gamma=b_\Gamma\,2^\ell\prod_{i<j}m_{ij}!.
\]
Indeed, each such vertex permutation permits arbitrary bijections of
parallel edges and independent exchanges of the two ends of each loop.
Trivalence permits at most one loop at any vertex.

The checker enumerates adjacency-preserving permutations by extending
partial vertex bijections. Counts of closed walks of lengths \(1\) to
\(11\) at each vertex restrict the candidates. Equal hashes always
lead to a direct comparison, so hash collisions only enlarge the search.
This procedure both determines \(b_\Gamma\) and excludes isomorphisms
between distinct entries. The final completeness check is the orbit
identity
\begin{equation}\label{eq:coremass}
  \sum_{\Gamma}\frac{n!\,6^n}{a_\Gamma}=C_n .
\end{equation}
For instance, at \(g=2\) the triple edge and the pair of loops joined
by a bridge have automorphism orders \(12\) and \(8\), giving
\(6+9=15=C_2\). At \(g=9\) the two counts agree at
\[
 C_{16}=1\,163\,331\,376\,286\,067\,618\,236\,006\,400\,000.
\]
The largest pairing count needed is \(47!!<2^{100}\).
All summands in the recurrence are nonnegative and their sum is
at most \(A_n\). The calculation uses unsigned \(128\)-bit integers.

\paragraph{Checking individual maps.}
A binary record consists of a target index and a sign, each stored
as a signed little-endian \(32\)-bit integer, followed by a row-major
signed-byte matrix. The matrix is padded to \(8\times8\) through
eight loops, and has size \(9\times9\) at nine loops. For an
automorphism the target also specifies the source. For each
non-loop edge of each core the checker reads three consecutive
records in the order of the displayed resolutions.

For each record assign the proposed matrix rows to the source chords
and extend by the two conservation identities. The target uses its
standard basis. The checker searches for a bijection of half-edges
preserving vertices, mates and the assigned labels, with the specified
product of local signs. At a new vertex a previously matched neighbour
forces its image vertex. At that image all local permutations compatible
with the labels and mates are tested. Each accepted bijection realizes
the proposed record, including its sign. Consequently every input
matrix used in \eqref{eq:coresign} or \eqref{eq:coretriple} is
unimodular.

For speed, a vector \(v\) of length \(g\) is represented during this
search by \(\sum_{j=1}^{g}3^{j-1}v_j\). The digits of every proposed
chord row and of every target half-edge label are checked individually
to lie in \(\{-1,0,1\}\). On this set the representation is injective
by uniqueness of balanced ternary. Thus a match on the source chords
certifies their full vector labels. The other source labels follow
uniquely by conservation. This argument only needs injectivity on
the chords being compared. Even before a map has been accepted, the
absolute value of a tree-edge label is at most \(g(3^g-1)/2\), by
summing across the cut of that tree edge.

\subsection{Polynomial elimination in arbitrary odd degree}\label{subsec:coreelim}

For each current representative \(i\) keep a subspace \(K_i\subseteq
\mathbb Q^g\) such that
\[
 P_i(x+k)=P_i(x)\qquad(k\in K_i).
\]
Initially \(K_i=0\). Also keep an ordered list of signed symmetries
\((s,M)\) satisfying \eqref{eq:coresign}, starting with the identity
and the verified automorphisms. A word in the list has sign the
product of the signs and matrix the ordered product. Write
\(\operatorname{row}(D)\) for the row space of \(D\) over \(\mathbb Q\).

\begin{lemma}[Shear]\label{lem:shear}
Let \(P\) be invariant under translations by \(K\), and suppose
\(P(xU)=\pm P(x)\) with a fixed sign. Put \(D=U-I\). If
\[
 \operatorname{row}(D^2)\subseteq K,\qquad
 \dim(K+\operatorname{row}(D))=\dim K+1,
\]
then \(P\) is invariant under translations by \(K+\operatorname{row}(D)\).
\end{lemma}
\begin{proof}
For \(j\geq2\) the rows of \(D^j=D^{j-2}D^2\) lie in \(K\).
The binomial expansion gives, for every integer \(a\geq0\),
\[
 P(x)=P(xU^{2a})=P(x+2a\,xD).
\]
Thus \(P(x+t\,xD)=P(x)\) identically in \(t\). If \(xD\notin K\),
the class of \(xD\) spans \((K+\operatorname{row}(D))/K\).
For fixed \(v\in K+\operatorname{row}(D)\) the polynomial
\(P(x+v)-P(x)\) therefore vanishes off a proper linear subspace.
It vanishes everywhere since \(\mathbb Q\) is infinite.
\end{proof}

The following rules give the mathematical content of the operation
lists in \path{loops/data/}. A row of \eqref{eq:coretriple} is always
expressed in the current representatives before a rule is applied.
A term whose representative is known to vanish is removed, with the
multiplicities of the other terms retained.

\paragraph{Symmetry rules (\texttt{K}, \texttt{S}, \texttt{Z}).}
For \((s,M)\) a signed symmetry, \(P_i((x+k)M)=sP_i(x+k)=P_i(xM)\),
so \(K_i M\) can be adjoined to \(K_i\). The operation \texttt{K} closes
the span under the recorded symmetries by processing new independent
rows until none remain. The operation \texttt{S} takes a positive
power of a word in the symmetries and checks both hypotheses of
Lemma~\ref{lem:shear}. The operation \texttt{Z} uses
\(\operatorname{row}(M+sI)\subseteq K_i\). In this case
\[
 sP_i(x)=P_i(xM)=P_i(-sx)=-sP_i(x),
\]
so the representative vanishes.

\paragraph{One and two terms (\texttt{R}).}
One remaining term forces its polynomial to vanish by invertibility
of its matrix. For two remaining terms one has
\[
 sP_i(xA)+tP_j(xB)=0
 \quad\Longrightarrow\quad
 P_i(y)=-stP_j(yM),\qquad M=A^{-1}B,
 \qquad s,t\in\{1,-1\}.
\]
If \(i=j\), record the resulting signed symmetry. Otherwise replace
\(i\) by \(j\), adjoin \(K_i M\) to \(K_j\), and transfer every
symmetry \((\varepsilon,T)\) of \(i\) to
\((\varepsilon,M^{-1}TM)\) of \(j\). This follows by evaluating the
replacement formula at \(yT\). Successive replacements compose by
multiplying the signs and matrices in order.

\paragraph{Three terms (\texttt{T}).}
Suppose two terms have the same representative and the row reads
\[
 sP_i(xA)+tP_i(xB)+wP_h(xC)=0.
\]
For a signed symmetry \((\varepsilon,M)\) of \(i\), check
\begin{equation}\label{eq:corecancel}
 \operatorname{row}(B+st\varepsilon AM)\subseteq K_i .
\end{equation}
Then \(P_i(xB)=P_i(-st\varepsilon xAM)=-stP_i(xA)\).
Thus \(P_h=0\) by invertibility of \(C\).
The checker can equivalently multiply the matrix in
\eqref{eq:corecancel} on the left by \(A^{-1}\).

\subsection{A five-loop example with explicit edge maps}\label{subsec:fiveloop}

We give the edge data for \path{loops/verify/example.py} so that one
shear can be checked by hand. Figure~\ref{fig:fivecore} shows both
cores. In the following arrays \(ij\) denotes an edge from vertex
\(i\) to vertex \(j\). The two copies of \(07\) are distinct.
\begin{figure}[htbp]
\centering
\includegraphics[width=.82\linewidth]{figures/cores.pdf}
\caption{The highlighted edge of \(A\) gives the three resolutions
\(A,A,B\). An automorphism of \(B\) acts by \(-I\) on cohomology and
preserves the product of the vertex signs.}
\label{fig:fivecore}
\end{figure}
\[
\begin{array}{c|rrrrrrrrrrrr}
 e&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 A&06&07&07&15&16&17&23&24&26&34&35&45\\
 B&06&07&07&15&16&17&24&25&26&34&34&35
\end{array}
\]
The chord lists are \((2,5,9,10,11)\) and \((2,5,8,10,11)\),
respectively. Resolve edge \(6\) of \(A\). The common chords of the
three resolutions are the chords of \(A\). The table gives images of
the directed edges, with a bar indicating reversal in the target.
The first two rows are automorphisms.
\[
\begin{array}{c|rrrrrrrrrrrr}
 &0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 A\to A &0&1&2&3&4&5&7&6&8&\bar9&11&10\\
 B\to B &\bar5&\bar1&\bar2&\bar8&\bar4&\bar0&
    \overline{11}&\bar7&\bar3&\bar9&\overline{10}&\bar6\\
 I\to A &0&1&2&3&4&5&6&7&8&9&10&11\\
 H\to A &0&1&2&3&4&5&6&9&8&7&10&11\\
 X\to B &0&1&2&3&4&5&\bar6&\bar9&8&\overline{10}&7&11
\end{array}
\]
Comparing the ordered triples of half-edges gives respectively
\(2,4,0,2,2\) reversals of cyclic order, hence sign \(+1\) in each
row. The automorphism of \(B\) acts by \(-I\), so \(P_B=0\).
For example, edge \(9\) in the \(H\)-resolution maps to edge \(7\)
of \(A\), whose class is \(-e_9^*+e_{11}^*\) in the chord basis
by conservation at vertex \(4\). Writing \(x=(x_1,x_2,p,q,r)\),
the maps \(A\to A\), \(H\to A\), \(X\to B\) fix the first two
coordinates and on the last three give
\[
\begin{aligned}
 (p,q,r)S&=(-p,r,q),\\
 (p,q,r)T&=(-p,q,r+p),\\
 (p,q,r)U&=(-q,-p,r-q).
\end{aligned}
\]
In this notation \(P_A(xS)=P_A(x)\) and
\(P_A(x)+P_A(xT)+P_B(xU)=0\), so \(ST\) acts with sign \(-1\)
on \(P_A\). Its square sends \((p,q,r)\) to \((p,q-p,r-p)\).
The difference from the identity has rank one and square zero.
Lemma~\ref{lem:shear} gives
\[
 P_A(x_1,x_2,p,q+t,r+t)=P_A(x_1,x_2,p,q,r).
\]
This eliminates one variable for every odd \(u\). Further relations
are needed to force \(P_A=0\).

\subsection{The finite checks through eight loops}\label{subsec:corecheck}

The replay in \path{loops/verify/exact.py} reads a sequence of
operations. Each line identifies either a representative and a word
in its symmetries, a representative for closure, or a zero-based IHX
row and any additional data required by that rule. A representative
index is followed through its successive replacements to the current
root. The program stores each composite after use.
Membership in a rational row space is checked by integer elimination.
For a pivot \(v_j\ne0\) in row \(v\), replace \(r\) by
\(v_j r-r_jv\). A nonzero residual row is divided by the greatest
common divisor of its entries before insertion. An inverse used in
a change of variables is checked by multiplication against the identity.

The following table gives the results of \texttt{python3 loops/verify.py}
for the corresponding loop numbers. The maps column counts verified
automorphism records, with repetitions allowed. The last column counts
representatives still present after the operations.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
\(g\)&Cores&Maps&IHX triples&Operations&Remaining\\
\midrule
2&2&8&4&2&0\\
3&5&24&24&13&0\\
4&17&90&131&50&0\\
5&71&388&749&274&0\\
6&388&2\,176&5\,198&1\,759&0\\
7&2\,592&14\,624&42\,192&12\,220&0\\
8&21\,096&118\,686&404\,669&104\,405&0\\
\midrule
9&204\,638&1\,141\,453&4\,526\,047&740\,661&45\,002\\
\bottomrule
\end{tabular}
\end{center}
The last row uses the extra rules below. The files
\path{loops/expected/} record the counts by operation.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:fixedloops}]
Fix any odd \(u>0\) and any \(\lambda\in\mathcal P_{g,u}^*\).
The census exhausts the possible cores. Each operation preserves every
identity used to express an eliminated polynomial in terms of the
remaining ones. For \(2\leq g\leq8\) the checker verifies that every
core ultimately maps to a representative proved zero.
Thus every polynomial in \eqref{eq:dualcore} vanishes. Polarization and
the spanning property give \(\lambda=0\). The tree and wheel arguments
cover \(g=0,1\).
\end{proof}

\subsection{The additional elimination rules at nine loops}\label{subsec:coresnine}

The program \path{loops/verify/verify_extra.py} reads
\path{loops/data/extra9.txt}. It permits replacements of the form
\(P_i(y)=s2^aP_j(yM)\) with \(a\in\mathbb Z\).
Exponents add under composition, while transport of symmetries and
translation spaces is unchanged. For example, two surviving terms
with coefficients \(s2^a,t2^b\) give the multiplier
\(-st2^{b-a}\) in the one- and two-term rule
(\texttt{R} or \texttt{V}). In a self-identification with nonzero
exponent, the polynomial vanishes. Indeed, substitution by \(M\)
preserves the lattice of integral homogeneous polynomials of degree
\(u\), as does substitution by \(M^{-1}\). Any rational eigenvalue
and its reciprocal must therefore be algebraic integers, hence the
eigenvalue is \(1\) or \(-1\). This excludes a signed nontrivial
power of two.

\paragraph{Equal terms (\texttt{B}).}
Suppose the relation is
\[
 s2^a P_i(xA)+t2^a P_i(xB)+w2^b P_h(xC)=0.
\]
Given a symmetry \((\varepsilon,M)\) of \(i\), the condition
\(\operatorname{row}(B-st\varepsilon AM)\subseteq K_i\)
makes the first two terms equal. Solving for \(P_i\) gives
\[
 P_i(y)=-sw\,2^{b-a-1} P_h(yA^{-1}C).
\]
With the opposite sign in the inclusion one recovers
\eqref{eq:corecancel}, valid whenever the two powers of two agree.

\paragraph{Cancellation on a quotient (\texttt{P}).}
In the same relation set \(D=C^{-1}(B+st\varepsilon AM)\).
It suffices for vanishing of \(P_h\) to have
\[
 \operatorname{row}(D)\subseteq K_i+K_hD.
\]
Indeed, for each \(y\) choose \(k\in K_h\) such that \((y-k)D\in K_i\).
At \(x=(y-k)C^{-1}\) the first two terms cancel. The third gives
\(P_h(y)=P_h(y-k)=0\).

\paragraph{Intersection of translation spaces (\texttt{J}).}
For three terms with representatives \(i,j,h\), arguments
\(xA,xB,xC\) and arbitrary nonzero coefficients, the checker adjoins
\[
 \bigl(K_i A^{-1}\cap K_j B^{-1}\bigr)C
 \quad\text{to }K_h.
\]
Subtract the equation at \(x\) from the equation at \(x+v\) for any
\(v\in K_i A^{-1}\cap K_j B^{-1}\). The first two differences vanish.
As \(xC\) ranges over the entire space, the remaining equality gives
translation invariance by \(vC\). In the integer elimination for the
intersection each row keeps track of its contribution from the second
space. Whenever the combined row reduces to zero this contribution
also lies in the first space, with the opposite sign.

After \(740\,661\) operations, \(142\,371\) of the \(204\,638\) cores
are known to vanish. The other \(62\,267\) are expressed in terms of
\(45\,002\) representatives. The numbers of representatives by
\(\dim K_i=0,1,2,3,4,5\) are respectively
\(40\,200,\ 4\,431,\ 329,\ 20,\ 11,\ 11\).
The generated file \path{refined9.tsv} records each surviving index,
its representative and the dimension of the certified translation
space. These are counts of the terms in an elimination procedure.
They provide no positive lower bound on the dimension of
\(\mathcal P_{9,u}\).

\section{Four loops with two commuting colors}\label{sec:colour}

Allow \(a\) legs of one color and \(b\) of a second color. Impose
AS, IHX and the commuting-leg relation of \cite{Kuperberg}.
Under the last relation a vertex incident to two legs of different colors gives zero.
For two legs of the same color this already follows from AS. Thus
adjacent legs can be interchanged along an edge by IHX. We write
\(\mathcal P_{g,(a,b)}^{\mathrm{com}}\) for this quotient. All the
claims below about colored diagrams refer to this precise convention.

\begin{theorem}\label{thm:colour}
For \(a,b\geq0\) with \(a+b\) odd,
\(\mathcal P_{4,(a,b)}^{\mathrm{com}}=0\).
\end{theorem}
\begin{proof}
For each core \(\Gamma\), the map of Section~\ref{subsec:coremodel}
now has domain
\[
  \operatorname{Sym}^{a} V_\Gamma\otimes\operatorname{Sym}^{b} V_\Gamma,
  \qquad V_\Gamma=H^1(\Gamma;\mathbb Q).
\]
Indeed, vertex slides apply separately in each color and the commuting
relation removes the term that brackets two adjacent legs. The maps
span because any nontrivial attached tree with two sibling leaves
vanishes. Dualizing and polarizing separately gives a polynomial
\(P(x,y)\) of bidegree \((a,b)\). Each signed map acts on both
variables by the same matrix. In particular
\(P(-x,-y)=-P(x,y)\).

For one core let \(K_0\) be a known subspace of directions of
translation invariance in \emph{each} variable separately. An
individual shear in the simultaneous action need not separate the two
variables. Instead, suppose that two signed symmetries with matrices
\(I+D_i\) satisfy
\[
 \operatorname{row}(D_i^2)\subset K_0,\qquad
 xD_i\equiv\alpha_i(x)w\pmod{K_0},\quad i=1,2,
\]
where \(w\notin K_0\) and \(\alpha_1,\alpha_2\) are independent linear
forms. For any positive integer \(m\), every term of order at least two
in \(x(I+D_i)^{2m}\) lies in \(K_0\) since
\(\operatorname{row}(D_i^j)\subseteq\operatorname{row}(D_i^2)\) for
\(j\geq2\). The sign has disappeared. Polynomial continuation from
\(t=2m\) gives
\[
 P(x+t\alpha_i(x)w,y+t\alpha_i(y)w)=P(x,y).
\]
Taking the two derivatives in \(t\) at zero yields
\[
 \begin{pmatrix}
 \alpha_1(x)&\alpha_1(y)\\
 \alpha_2(x)&\alpha_2(y)
 \end{pmatrix}
 \begin{pmatrix}\partial_w^x P\\ \partial_w^y P\end{pmatrix}=0.
\]
There are \(x,y\) for which the coefficient matrix is the identity.
Its determinant is therefore nonzero in the polynomial ring.
Multiplying by the adjugate and using the absence of zero divisors
gives both derivatives identically zero. Thus \(K_0\) may be enlarged
by \(\mathbb Qw\).

\paragraph{One certificate step.}
The first instruction of type \texttt{C} in
\path{loops/verify/two_color/color4.txt} is
\begin{center}\ttfamily C 4 2 2 7 -1 2 2 10\end{center}
It operates on core \(4\) with \(K_0=0\). The separator \(-1\)
splits the two blocks. Square the products with generator indices
\((2,7)\) and \((2,10)\), respectively, and subtract the identity.
Generators are numbered from zero, beginning with the identity and
then the signed maps in file order followed by the maps obtained by
earlier IHX steps. The increments are
\[
 D_1=\begin{pmatrix}
 -1&-1&0&0\\1&1&0&0\\-1&-1&0&0\\0&0&0&0
 \end{pmatrix},\qquad
 D_2=\begin{pmatrix}
 0&0&0&0\\0&0&0&0\\-1&-1&0&0\\0&0&0&0
 \end{pmatrix}.
\]
Both squares vanish. Their common image for the row action is
spanned by \(w=(1,1,0,0)\), and the forms
\(-x_1+x_2-x_3\) and \(-x_3\) are independent.

\paragraph{Exhaustion.}
The four-loop input consists of \(17\) trivalent cores. For this
small case \path{map4.py} checks non-isomorphism using the \(6!\)
permutations of vertices, verifies the full mass \(32\,221\,800\)
and checks \(90\) signed automorphisms and \(131\) IHX triples.
The file \path{verify4.py} in the same directory applies the
following \(48\) operations. Every application of the paired rule
uses the same old \(K_0\) for the two increments.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Operation & Applications & Cores eliminated\\
\midrule
IHX with a single surviving term & 10 & 10\\
IHX giving a signed symmetry & 26 & 0\\
Paired shears on cores \(4,11,15,8\) & 4 & 0\\
Closure of directions on core \(8\) & 1 & 0\\
Oddness modulo the known directions & 7 & 7\\
\midrule
Total & 48 & 17\\
\bottomrule
\end{tabular}
\end{center}
For the last rule, \(P(xM,yM)=sP(x,y)\) and
\(\operatorname{row}(M+sI)\subseteq K_0\) imply
\(sP(x,y)=P(-sx,-sy)=-sP(x,y)\). No step uses a numerical value of
either degree. All dual polynomials vanish, giving the result.
\end{proof}

\section{Five trivalent graphs at nine loops}\label{sec:nine}

\subsection{Restriction to five cores}

A connected trivalent graph with loop number nine has \(16\) vertices
and \(24\) edges. In the zero-based numbering of
\path{loops/data/cores9.tsv.xz}, let \(\Gamma_1,\ldots,\Gamma_5\)
have indices
\[
  150384,\qquad 150289,\qquad 148889,\qquad 149595,\qquad 149156.
\]
To specify them independently of this numbering, put the vertices
\(0,\dots,15\) clockwise on a cycle and add the following matchings.
Each pair \((p,q)\) denotes the edge joining vertices \(p\) and \(q\).
\begin{center}
\footnotesize
\begin{tabular}{@{}c@{\quad}l@{}}
\toprule
Core & Eight edges in addition to the Hamiltonian cycle\\
\midrule
1 & \((0,11),(1,4),(2,10),(3,7),(5,15),(6,13),(8,12),(9,14)\)\\
2 & \((0,5),(1,12),(2,6),(3,14),(4,8),(7,10),(9,13),(11,15)\)\\
3 & \((0,11),(1,14),(2,7),(3,9),(4,13),(5,12),(6,10),(8,15)\)\\
4 & \((0,10),(1,11),(2,6),(3,14),(4,9),(5,12),(7,15),(8,13)\)\\
5 & \((0,7),(1,6),(2,11),(3,5),(4,10),(8,14),(9,12),(13,15)\)\\
\bottomrule
\end{tabular}
\end{center}
\begin{figure}[htbp]
\centering
\includegraphics[width=.83\linewidth]{figures/nine.pdf}
\caption{Five generating cores. The polygon belongs to the graph.
The eight additional edges are drawn in teal. Crossings in the
interior are not vertices. The choice of cyclic orders affects the
sign of each map but not its image.}\label{fig:nine}
\end{figure}

\begin{theorem}\label{thm:nine}
For every odd \(u\geq1\), the map
\[
 \bigoplus_{j=1}^5 \operatorname{Sym}^u H^1(\Gamma_j;\mathbb Q)
   \longrightarrow \mathcal P_{9,u},\qquad
 (v_1,\ldots,v_5)\longmapsto
 \sum_{j=1}^5\Phi_{\Gamma_j}(v_j)
\]
is onto. In particular \(\dim\mathcal P_{9,u}\leq5\binom{u+8}{8}\).
\end{theorem}
\begin{proof}
Suppose a functional on the target annihilates these five images.
Section~\ref{subsec:coresnine} reduces the entire family to
\(45\,002\) representatives. In \path{loops/data/reduce9.tsv}
the first column is a representative and the second column is
either \(-1\), for one of the five hypotheses, or a zero-based IHX
triple index \(r\). Process the rows in order. Read the three records
beginning at byte \(3\cdot89r\) of the uncompressed \path{ihx9.bin}.
Replace each surviving index by its representative, keeping repeated
occurrences. Delete terms already proved zero. The test on every
noninitial row is that the remaining list consists of the single
entry in the first column. Both the changes of coordinates in IHX
and the recorded identifications are invertible, with nonzero
scalar multipliers. Thus the remaining polynomial is identically zero.

For example, the first row assumes vanishing at \(150384\). The next
uses \(r=3306203\), with signed indices
\[
 (+150384,\ -150384,\ -151719).
\]
The two appearances of \(150384\) may have different arguments.
Both vanish by hypothesis, so \(151719\) vanishes. The verifier
\path{loops/verify/reduction.py} checks \(44\,997\) such deductions,
the five designated initial rows and the equality of the resulting set
with the full set of representatives. Polarization now shows that the
annihilating functional vanishes. Duality and
\(\dim H^1(\Gamma_j;\mathbb Q)=9\) give the two assertions.
\end{proof}

\subsection{A character bound in degree 21}
For a subgroup \(H\) of automorphisms preserving the overall vertex
sign, the allowed homogeneous polynomials are \(H\)-invariant.
Averaging over the group is a projector. Taking its trace in degree
\(u\) gives
\[
  b_H(u)=\frac{1}{|H|}\sum_{\gamma\in H}
       [z^u]\det(I-z\gamma^*|_{H^1})^{-1}.
\]
Indeed, over a splitting field each finite-order element is
diagonalizable and the sum of the eigenvalues on all monomials is
the indicated coefficient. The following subgroups suffice. The
first and third cores use the identity alone. On the second take
\(s(i)=1-i\bmod 16\), and on the fourth take the involution \(t\)
below. On the fifth use \(\{1,v,w,vw\}\), where
\begin{align*}
 t&=(0\,1)(2\,15)(3\,14)(4\,13)(5\,8)(6\,7)(9\,12)(10\,11),\\
 v&=(0\,6)(1\,7)(2\,8)(3\,14)(4\,13)(5\,15)(9\,11)(10\,12),\\
 w&=(0\,10)(1\,9)(2\,8)(3\,14)(4\,15)(5\,13)(6\,12)(7\,11).
\end{align*}
Each permutation preserves the edge set. To compute its vertex sign
order the three neighbors at each vertex by increasing label and
multiply the signs of the induced reordering at the image vertices.
The product is \(+1\) for each displayed group element.
The trace on \(H^1\) can be calculated from the two terms of the
cochain complex. If \(F\) counts fixed vertices, \(E_+\) counts
pointwise fixed edges and \(E_-\) counts reversed edges, then
\[
 \tau=1-F+E_+-E_- .
\]
The \(1\) is the trace on \(H^0\) of the connected graph. For an
involution the multiplicities of \(+1,-1\) are
\((9+\tau)/2,(9-\tau)/2\). Hence for \(u=13\) the needed coefficient is
\[
 c(\tau)=[z^{13}](1-z)^{-(9+\tau)/2}(1+z)^{-(9-\tau)/2}.
\]
We have \(c(9)=203490,\ c(-3)=-1638,\ c(1)=210\). For example,
\(c(-3)\) is the coefficient in
\((1-z^2)^{-3}(1+z)^{-3}\), hence equals
\(-\sum_{j=0}^6\binom{j+2}{2}\binom{15-2j}{2}\).
The trace lists on the five cores are
\((9),(9,-3),(9),(9,-3),(9,-3,-3,1)\), up to ordering.
By Theorem~\ref{thm:nine} this gives
\begin{align*}
 \dim_{\mathbb Q}\mathcal P_{9,13}
  &\leq 203490+100926+203490+100926+50568\\
  &=659400 .
\end{align*}
The same calculation is performed from the signed matrices by
\path{character.py} and from the matchings by \path{subgroups.py}.
The second implementation uses the vertex permutations in
\path{matchings.txt} to compare the drawings with the exact core
records. The bound is compatible with dimension zero. No independence
of the five images is asserted.

\subsection{Additional checks on the surviving graphs}
Two graph computations track the stage before the five hypotheses are
imposed. To detect a bridge, number vertices by discovery time in a
depth-first search and keep the least number reachable from each
subtree by tree edges followed by at most one back edge. For a tree
edge joining a parent to a child the edge is a bridge precisely when
this minimum at the child exceeds the discovery time of the parent.
The parent \emph{edge} is skipped, so a parallel edge is retained.
For every bridge found, the smaller side has one vertex, necessarily
carrying a loop. The numbers with \(0,1,2,3\) bridges respectively are
\[
\begin{array}{c|rrrr}
 &0&1&2&3\\ \hline
 \text{surviving cores}&18119&25827&14919&3402\\
 \text{representatives}&15668&20032&8339&963
\end{array}
\]
The separate Hamiltonian search starts at a vertex of minimum degree
and extends a simple path until it closes after visiting every
vertex or all extensions have failed. A core with a loop cannot have
such a cycle here. Of the \(62\,267\) surviving cores, \(17\,062\)
admit one, with \(14\,991\) distinct representatives. These counts,
from \path{bridges.py} and \path{hamilton.py}, describe the reduction
and are not needed for its surjectivity.

\section{Disjoint cycles in a minimal nonvanishing family}\label{sec:minimal}

We give necessary conditions for the failure of odd-leg vanishing at
an arbitrary loop number. Two choices of minimum play different roles.
The first, made at fixed $(g,u)$, controls the arguments of a polynomial.
The second compares different loop numbers and permits cutting and
rejoining edges. Both concern the diagram spaces. They impose no
assumption that a nonzero diagram is detected by the knot $8_{17}$.

\subsection{Choosing the cycles}

Fix $g\geq2$, odd $u$, and a nonzero functional
$\lambda\in\mathcal P_{g,u}^{*}$. Write
$P_\Gamma(x)=\lambda(\Phi_\Gamma(x^u))$ as in
\eqref{eq:dualcore}. The support of this family consists of the
trivalent cores $\Gamma$ with $P_\Gamma\not\equiv0$. Changing vertex
orders changes at most the sign, so the support is well defined.

In each core in the support, take any collection of pairwise
vertex-disjoint simple cycles. We allow a loop as a cycle of length one
and a pair of parallel edges as a cycle of length two. Sort the lengths
in nondecreasing order and append $+\infty$ until there are $2g-2$
entries. Minimize this list lexicographically over both the core and
the collection. Denote a minimizing choice by
\[
  \Gamma,\qquad C_1,\ldots,C_k,\qquad
  J_1\leq\cdots\leq J_k,\qquad J_i=|C_i|.
\]
There are only finitely many choices up to isomorphism. The vertices
off the selected cycles induce a forest $\mathcal F$, since adding a
cycle disjoint from all $C_i$ would decrease the padded list.

\begin{lemma}\label{lem:minperiods}
Orient the selected cycles and put $p_i=x(C_i)$ for
$x\in V_\Gamma=H^1(\Gamma;\mathbb Q)$. There is a homogeneous polynomial
$Q$ of degree $u$ such that
\begin{align}
  P_\Gamma(x)&=Q(p_1,\ldots,p_k),\label{eq:minperiods}\\
  Q(p_1,\ldots,-p_i,\ldots,p_k)
   &=(-1)^{J_i}Q(p_1,\ldots,p_i,\ldots,p_k).
   \label{eq:minparity}
\end{align}
\end{lemma}

\begin{proof}
At every vertex on a selected cycle choose the cyclic order
(incoming flag, side flag, outgoing flag). The side flag is the unique
half-edge off the cycle at that vertex. We keep names on the edges
and transport the remaining cyclic orders without change.

\smallskip\noindent
\emph{Swapping side flags.}
Let an edge of $C_i$ with $J_i\geq2$ have flags $l,r$ and be directed
from the vertex with flags $(s,a,l)$ to the vertex with flags $(r,b,t)$.
The IHX relation exchanges the side flags $a,b$. In the exchanged term
the cycle orders are $(s,b,l)$ and $(r,a,t)$. With these orders its
sign in the relation is opposite to that of the initial term. Indeed,
the three pairs of cyclic orders with all signs positive are
\[
 \big((s,a,l),(b,t,r)\big),\quad
 \big((a,b,l),(s,t,r)\big),\quad
 \big((b,s,l),(a,t,r)\big).
\]
The middle pair puts $a,b$ on a common vertex off a cycle of length
$J_i-1$. For $J_i=2$ the shortened cycle is a loop. The other selected
cycles survive. The middle term is therefore zero for \emph{all}
arguments, by minimality of the list. Reversing the first cyclic order
in the last pair gives exactly the exchanged term.

Consequently, when a cochain has value zero on the edge being resolved,
the two orders of the side flags give equal polynomial values with
the same entries on the other named edges. This is the cochain
identification through the contraction of the central edge. The same
argument applies after any number of such swaps, since the lengths of
the displayed cycles have stayed fixed.

\smallskip\noindent
\emph{Moving the nonzero entry.}
Fix $C=C_i$ of length at least two and an edge $e\colon v\to w$ on it.
By adding a coboundary we may arrange that $e$ carries $p=x(C)$ and
every other edge of $C$ carries zero. The swaps along the path
$C\setminus e$ realize arbitrary permutations of the side flags.
In particular, we can position any two distinct side flags $a,b$ at
$v,w$.

Let $\eta_a$ be the class of the elementary cochain on the edge of
$a$, oriented out of the cycle vertex at $a$, and similarly for $b$.
To exchange the flags across $e$, first add $\delta f$ where $f(v)=p$
and $f$ is zero elsewhere, with
$(\delta f)(ij)=f(j)-f(i)$. This sets the value on $e$ to zero.
Perform the exchange, then subtract $\delta f$ on the new graph.
The entries on the cycle are restored. The side flag $a$ carries away
an increment $-p$ and $b$ acquires $+p$, in the respective outgoing
orientations, as in Figure~\ref{fig:minswap}. If the flags belong
to one edge, both signed contributions
are included. Undo the permutation of the flags using just the path
$C\setminus e$. On the original graph we obtain
\[
 P_\Gamma(x)=P_\Gamma\bigl(x+p(\eta_b-\eta_a)\bigr).
\]
The period $p$ is unchanged. For $p\ne0$, iteration gives equality
at infinitely many points of the line in direction $\eta_b-\eta_a$.
Polynomiality gives equality along the line, and the identity extends
to $p=0$ since $x\mapsto x(C)$ is a nonzero linear form.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/cycles.pdf}
\caption{Moving the period off the top edge, exchanging the two
side flags and restoring the period. The cycle runs from left to
right along the top edge. The numbers next to the side flags are
increments in their outgoing orientations.}\label{fig:minswap}
\end{figure}

The sum of all the outgoing side classes on $C$ is zero, by the
coboundary of the indicator of its vertex set. Thus every side class
is a rational linear combination of their differences, and is itself
a direction of constancy. If $J_i=1$, the sole side edge is a bridge
and its class is already zero.

\smallskip\noindent
\emph{Passing to periods.}
Deleting all side edges leaves the disjoint cycles and the forest.
Restriction of cochains to this spanning subgraph induces a surjection
on $H^1$ with kernel spanned by the classes of the deleted edges.
Indeed, whenever a restriction is a coboundary, subtract the same
vertex coboundary on the original graph. Hence the quotient by the
side classes has coordinates exactly $p_1,\ldots,p_k$.
This proves \eqref{eq:minperiods}.

Reflecting $C_i$ reverses its period and exchanges the two cycle
flags at each of its $J_i$ vertices. Restore any displaced side
flags by the sign-preserving permutations just proved. One may use
cochains supported on one edge of each cycle, since the other
entries no longer affect the value. For a loop the reflection
interchanges its two flags, and for a digon it exchanges the two
parallel edges. Antisymmetry now gives \eqref{eq:minparity}.
\end{proof}

\subsection{Consequences for the forest and the occupied positions}

Choose a monomial $p_1^{r_1}\cdots p_k^{r_k}$ with nonzero coefficient in
$Q$. Let $T$ count the vertices of $\mathcal F$. Then
\begin{equation}\label{eq:minforestparity}
 r_i\equiv J_i\pmod{2},\qquad \sum_i r_i=u,\qquad
 T=2g-2-\sum_i J_i\equiv1\pmod{2}.
\end{equation}
In particular the forest is nonempty and some selected cycle is odd.
Place $r_i$ legs on $C_i$, using the cycle orientation to order each
new vertex. To see the normalization, let $x_i$ be the class of a
single oriented edge cochain on $C_i$ with period one. Expanding
$P_\Gamma(\sum_i p_i x_i)$ gives
\[
 \lambda\!\left(\Phi_\Gamma\left(\prod_i x_i^{r_i}\right)\right)
 =\frac{\prod_i r_i!}{u!}
 [p_1^{r_1}\cdots p_k^{r_k}]Q\ne0 .
\]
Polarizing \eqref{eq:minperiods} shows that redistributing these legs
along their respective cycles leaves this value unchanged. Combining
this with the side-flag swaps shows that we may permute \emph{all}
attachments on each expanded cycle, including legs. Indeed, first
permute its non-leg attachments on the core, then redistribute the
legs. This argument also applies when two attachments are the ends
of one edge.

\begin{proposition}\label{prop:minforest}
A vertex of $\mathcal F$ has at most one edge to each selected cycle.
No edge outside the selected cycles joins two vertices on the same
selected cycle. In particular $k\geq2$, and $k\geq3$ if $T=1$.
\end{proposition}
\begin{proof}
If two edges from a forest vertex meet one cycle, swapping their
attachments on the cycle preserves the nonzero value above. Exchanging
the two flags at the forest vertex gives an isomorphic result with
the opposite sign, a contradiction. A forest vertex with at most one
forest neighbor therefore meets at least two different cycles. When
$T=1$ it meets three.

For an extra edge with both ends on a cycle of length at least three,
move its attachments to consecutive core vertices. Its edge and the
intervening cycle edge form a digon. Replacing the old cycle by this
digon decreases the list, while the nonzero value is preserved. A
cycle of length one has only one available side flag. At length two
such an edge would use both side flags and the two vertices would
form an entire connected component, contradicting $T>0$.
\end{proof}

\subsection{Gluing at the least possible loop number}

For the rest of this section suppose that $g$ is the least loop
number for which $\mathcal P_{g,u}\ne0$ for \emph{some} odd $u$.
We keep the minimizing choice above at this $g$ and one such $u$.
The stronger minimum is necessary because cutting an edge adds
two legs. Put $\ell=J_1$, and denote by $m_{ij}$ the number of
edges running directly between distinct selected cycles $C_i,C_j$.

\begin{theorem}\label{thm:minmultiplicity}
For every selected cycle $C_q$ one has
\begin{equation}\label{eq:minmultiplicity}
 \sum_{\substack{j\ne q\\J_j=\ell}}m_{qj}\ \leq\ J_q-\ell .
\end{equation}
In particular, no two shortest cycles are joined by an edge, and
a cycle of length $\ell+1$ has at most one edge to all the shortest
cycles combined.
\end{theorem}

\begin{proof}
We first derive a relation in which multiplicities are explicit.
Fix the forest with its cyclic orders, the target cycle of each
forest attachment, and the expanded cycle lengths
$L_i=J_i+r_i$. Keep $L_i$ positions on cycle $i$, each with a side
flag. Let $c_i$ be the number of those positions required by the
forest. Allow arbitrary edges between the remaining positions,
including edges within one cycle. Write $M=(m_{ij})_{i\le j}$ for
their multiplicities, $|M|=\sum_{i\leq j}m_{ij}$, and
\[
 h_i(M)=c_i+2m_{ii}+\sum_{j\ne i}m_{\min(i,j),\max(i,j)},\qquad
 a_i(M)=L_i-h_i(M).
\]
Let $M_0$ denote the original multiplicities and set $n=|M_0|$.
For $|M|=n$ fill all unoccupied positions with legs, $a_i(M)$ on
cycle $i$. Use the cycle orders of Lemma~\ref{lem:minperiods} and
average the value of $\lambda$ independently over all permutations
of the side flags on each expanded cycle. For this average all
flags may be temporarily labelled. Divide the resulting average by
$\prod_i a_i(M)!$ and call the result $f(M)$. Set $f(M)=0$ for
an overfilled cycle or a disconnected diagram. The number of legs
is $u$ and a connected diagram has loop number $g$, since the
vertex counts are unchanged.

By construction $f(M_0)\ne0$. At other multiplicities we need only
the average, without any assertion of permutation invariance.
Moreover,
\begin{equation}\label{eq:minsupport}
  f(M)\ne0\quad\Longrightarrow\quad h_i(M)\geq\ell
   \quad\text{for all }i.
\end{equation}
Indeed, for $0<h_i(M)<\ell$ the core after removing the legs and
suppressing their bivalent vertices has a shorter cycle than the
chosen minimum. A cycle with $h_i(M)=0$ forms a separate wheel.

For a pair $e=\{i,j\}$, allowing $i=j$, let $E_e$ add one edge of
that type. Set $w_e=1$ if $i\ne j$ and $w_e=1/2$ if $i=j$. For all
$M$ with $|M|=n-1$ we claim
\begin{equation}\label{eq:minglue}
 \sum_e w_e f(M+E_e)=0 .
\end{equation}
If some completion is feasible and connected, the diagram before
completion has $u+2$ legs. It is either connected with loop number
$g-1$ or has two components of positive loop numbers summing to
$g$. In the latter case each component contains a cycle, as the
fixed forest has all of its attachments to cycles. At least one
component has odd leg count. Hence in either case the diagram
vanishes by minimality of $g$. If no connected completion exists,
\eqref{eq:minglue} is automatic.

Apply the sum of gluings over all unordered pairs of legs to this
zero diagram. Gluing removes the two univalent ends and joins the
two exposed edges. It respects AS and IHX since for labelled ends
each gluing leaves the local relation intact, and the sum descends
to indistinguishable legs. Evaluate on the connected part by
$\lambda$, extending by zero on disconnected diagrams. With
$b_i=a_i(M)$ legs before gluing, there are $b_i b_j$ choices for
$i\ne j$ and $\binom{b_i}{2}$ for $i=j$. Uniform averaging over
placements sends each such choice to the uniform average for the
completed edge type. Division by $\prod_i b_i!$ cancels the
multiplicities except for the factor $1/2$ on the diagonal. This
proves \eqref{eq:minglue}.

\smallskip\noindent
\emph{A consequence of the gluing relation.}
Fix a background array $B$ of $n-t$ edges and a nonempty index set
$U\subseteq\{1,\ldots,k\}$. Define $\delta_i=\ell-h_i(B)$, which
may be negative. Write $e\subset U$ if both ends are in $U$, and set
\[
 F_{B,U,t}(z)=
 \sum_{\substack{|M|=t\\m_e=0\text{ for }e\not\subset U}}
 f(B+M)\prod_{e\subset U}\frac{(w_e z_e)^{m_e}}{m_e!}.
\]
Suppose $\sum_{i\in U}\delta_i>t$. We show that for every $q\in U$
this polynomial vanishes whenever $z_e=\beta$ on pairs containing
$q$ and $z_e=\alpha$ on all other pairs in $U$.

We argue by induction on $t$, simultaneously for all backgrounds and
index sets. At $t=0$ a positive deficit forces vanishing by
\eqref{eq:minsupport}. For $t>0$ differentiate along the all-ones
vector. The factorials cancel the factors from differentiation, so
\eqref{eq:minglue} applied after $t-1$ internal additions gives
\[
 \frac{d}{ds}F_{B,U,t}(z+s\mathbf 1)
  =-\sum_{e\not\subset U} w_e F_{B+E_e,U,t-1}(z+s\mathbf 1).
\]
Each exterior pair decreases the deficit sum on $U$ by at most
one. The right-hand side is zero by induction at the stated
two-value specialization, which remains of the same form after a
common translation. Taking $z=0$ proves vanishing at all constant
vectors by homogeneity, for all $U$ at the current $t$.

Now translate by $s=-\beta$. Only additions avoiding $q$ survive.
For $\delta_q>0$ each is zero by \eqref{eq:minsupport}. Otherwise,
$\sum_{i\in U\setminus\{q\}}\delta_i>t$ and the remaining sum is
the constant-vector case just proved for $U\setminus\{q\}$. This
completes the induction.

\smallskip\noindent
\emph{Recovering the multiplicities.}
If \eqref{eq:minmultiplicity} fails, remove exactly
$t=J_q-\ell+1$ edges from $q$ to other shortest cycles, leaving
$B$. Take $U$ to consist of $q$ and the affected neighbors. Now
$\delta_q=1$ and the deficits of the neighbors sum to $t$. Use the
specialization $\alpha=0$, $\beta=1$. Every added edge must touch
$q$, and all $t$ other ends are needed to meet the neighbors'
deficits. Thus the original multiplicities are the unique possible
completion with nonzero value. Its contribution is a nonzero
rational multiple of $f(M_0)$, contradicting the vanishing just
proved.
\end{proof}

\begin{corollary}\label{cor:mincount}
Let $s$ count the shortest selected cycles and $c$ the connected
components of $\mathcal F$. Then
\[
 (k+s)\ell\leq 2g-2+2c .
\]
\end{corollary}
\begin{proof}
The forest has $T-c$ edges, leaving $3T-2(T-c)=T+2c$ attachments
to cycles. By Proposition~\ref{prop:minforest} and
Theorem~\ref{thm:minmultiplicity}, each of the $s\ell$ side flags
on shortest cycles leads to the forest or to a longer cycle. Thus
\[
 s\ell\leq T+2c+\sum_{i:J_i>\ell}(J_i-\ell)
        =2g-2+2c-k\ell .
\]
\end{proof}

The minimum in Lemma~\ref{lem:minperiods} is essential. On an
arbitrary core the shortened resolution can contribute to IHX,
and the argument need not produce a polynomial in disjoint cycle
periods. Also, a first nonzero odd term of a particular knot need
not occur at the least loop number for the entire diagram space.

\section{Nonvanishing and the first remaining degree}\label{sec:consequences}

\subsection{The even components}

The distinction between the logarithm and the full series is
important for asymptotic questions. We first compute a coefficient
which will propagate nonvanishing in the full series.

Let \(\omega_{2n}\) be the wheel with \(2n\) legs with the vertex
orientations in the wheels formula. A single loop can carry only
wheels, since a branching tree off the cycle has two sibling leaves.
For the normalization of Section~\ref{sec:parity} the one-loop
formula \cite[Sec.~1.2]{Marche} gives
\[
  L_{1,2n}(K)=c_{2n}\omega_{2n},\qquad
  \sum_{n\geq1} c_{2n} x^{2n} =
  \frac12\log\frac{\sinh(x/2)}{x/2}
  -\frac12\log\Delta_K(e^x).
\]
Here \(\Delta_K(t)\) denotes the symmetric Alexander polynomial with
\(\Delta_K(1)=1\). For \(K=8_{17}\) the Conway polynomial is
\(1-z^2-2z^4-z^6\) \cite{Atlas}. Substituting
\(z=e^{x/2}-e^{-x/2}\) gives
\[
  s=z^2=2(\cosh x-1),\qquad
  \Delta_K(e^x)=1-s-2s^2-s^3 .
\]
Thus \(-\tfrac12\log\Delta_K(e^x)=
\sum_{j\geq1}(s+2s^2+s^3)^j/(2j)\).
All coefficients on the right are nonnegative, and \(j=n\) alone
contributes \(1/(2n)\) to the coefficient of \(x^{2n}\).
Euler's product for the hyperbolic sine gives
\begin{align*}
 \frac12\log\frac{\sinh(x/2)}{x/2}
  &=\frac12\sum_{k\geq1}\log\left(1+\frac{x^2}{4\pi^2 k^2}\right)\\
  &=\sum_{n\geq1}\frac{(-1)^{n-1}\zeta(2n)}{2n(2\pi)^{2n}}x^{2n}.
\end{align*}
Since \(\zeta(2n)\le\zeta(2)<2\), we have
\[
 c_{2n}\geq\frac{1}{2n}
     \left(1-\frac{\zeta(2n)}{(2\pi)^{2n}}\right)>0 .
\]
The first three coefficients are
\[
 c_2=\frac{25}{48},\qquad
 c_4=\frac{7439}{5760},\qquad
 c_6=\frac{136181}{72576}.
\]
For an exact arithmetic check set \(y=x^2\), \(f(0)=1\) and
\(\log f(y)=\sum_{k\ge1}l_k y^k\). Matching \(f'=f(\log f)'\) gives
\(l_k=f_k-k^{-1}\sum_{j=1}^{k-1}j l_j f_{k-j}\).
The script \path{docs/wheels.py} applies this recurrence separately
to both terms.

For the metric Lie algebra \(\mathfrak{sl}_2\) put
\(H=\operatorname{diag}(1,-1)\) at each leg. Contraction of the Lie
brackets around the cycle evaluates the wheel, up to convention of
orientation, as
\(\operatorname{tr}((\operatorname{ad}H)^{2n})=2^{2n+1}\)
since the eigenvalues are \(0,2,-2\). This evaluation respects AS
and IHX. Each wheel is consequently nonzero. Projecting
\(\exp_{\sqcup}L\) onto the connected one-loop part recovers
\(L_{1,2n}\), which gives \(Z_{2n}(K)\neq0\) for all \(n\ge1\).
In particular \(Z_2(K)\neq0\). Removing the unknot wheels under
disjoint union drops the first logarithm and keeps this last
nonvanishing statement.

\subsection{The dichotomy for the full series}
\begin{proposition}\label{prop:propagate}
For \(K=8_{17}\), either every odd-degree component of \(Z(K)\)
vanishes or there is a least odd degree \(d_*\geq21\) such that
\[
   Z_{d_*+2k}(K)\ne0\qquad\text{for all }k\geq0 .
\]
In particular, vanishing on any unbounded sequence of odd degrees is
equivalent to vanishing in all odd degrees.
\end{proposition}
\begin{proof}
For projection \(\pi_d\) to degree \(d\), the Hopf grading and
group-likeness give, in positive bidegrees,
\begin{equation}\label{eq:propagate}
 (\pi_a\otimes\pi_b)\Delta Z_{a+b}(K)
       =Z_a(K)\otimes Z_b(K).
\end{equation}
Over a field, two nonzero factors have nonzero pure tensor. Take
\(b=2\) and use the calculation above. Nonvanishing propagates from
\(a\) to \(a+2\), and vanishing propagates in the opposite direction.
Corollary~\ref{cor:knot} excludes odd \(a<21\).
\end{proof}
The argument concerns the full homogeneous element. The logarithm is
primitive and has no mixed coproduct terms to which
\eqref{eq:propagate} could be applied.

\subsection{The first six bidegrees to test}

If \(d_*\) exists, every proper split \(a+b=d_*\) contains a smaller
odd summand. Equation~\eqref{eq:propagate} implies that \(Z_{d_*}\)
is primitive. In particular at degree \(21\), regardless of whether
that degree is nonzero,
\begin{align*}
 \chi^{-1}Z_{21}(K)
 &=L_{9,13}(K)+L_{11,11}(K)+L_{13,9}(K)\\
 &\quad +L_{15,7}(K)+L_{17,5}(K)+L_{19,3}(K).
\end{align*}
Indeed \(g+u=22\), even \(g\) is excluded by symmetry, \(g\leq8\)
by Proposition~\ref{prop:fixedloops}, and \(u=1\) by the one-leg
identity. These six terms belong to distinct direct summands, so
cancellation between bidegrees cannot occur. Only the first term is
covered by the five-core reduction.

For example, to settle the \(g=9\) term by diagram relations alone
one may take the five invariant polynomial spaces used in
Section~\ref{sec:nine}. Express each eliminated representative as a
linear combination of pullbacks of the five polynomials by reversing
the recorded dependencies. Every step introducing a new representative
uses an invertible argument map, and in the final list it occurs with
multiplicity one. Substitute these expressions in the original
symmetry and IHX equations. The resulting linear system has at most
\(659\,400\) scalar unknowns in polynomial degree 13. A zero kernel
would imply \(L_{9,13}(K)=0\). Even a nonzero solution surviving
all relations would still have to be evaluated on the knot.

\paragraph{Questions.}
Does \(Z_{2n+1}(8_{17})=0\) hold for every \(n\geq0\)?
Can one prove vanishing at a single much larger odd degree, or along
an unbounded sequence of odd degrees? Conversely, can one exhibit an
odd \(d\geq21\) and a rational weight system \(W\) for which
\(W(Z_d(8_{17}))\ne0\)? By Proposition~\ref{prop:propagate}, a
positive answer to the unbounded-sequence question would settle the
first question. A single nonzero evaluation would distinguish the two
orientations and would imply nonvanishing of every later odd component.

\section{Computational evidence and reproducibility}\label{sec:evidence}

The public repository \cite{Data} is
\begin{center}\small\projectlink\end{center}
\noindent The exact version for this work is \snapshotlink.
Paths in this article are relative to that directory. The SHA-256
digest of its top-level \path{SHA256SUMS} file is
\begin{center}
\footnotesize\texttt{cbefd2e796d12f147e92dba40a475dca89834f47804c0cf945d6ed9b267b6eb4}.
\end{center}
This digest identifies the inventory of evidence. A checksum verifies
file integrity. The mathematical arguments and the programs checking
their finite inputs play distinct roles in the following tests.

\subsection{Replaying the computations}
Use a 64-bit little-endian Linux system, Python 3.10 or later with
assertions enabled, NumPy, SymPy, Bash and a C++ compiler. The larger
degree modules require GCC with C++20 support, GNU Make and the nauty
distribution supplied with the data. Use an executable temporary
filesystem and preserve the original line endings.

\paragraph{Consistency checks.}
From the repository root, enter \path{kontsevich-8-17/} and run
\begin{verbatim}
bash check.sh
\end{verbatim}
This verifies hashes, the first wheel coefficients, the two coverage
tables, selected local calculations, the two-color certificate and a
five-loop calculation. Its successful completion uses saved outputs
for the largest degree computations. The \(1\,714\) index rows refer
to \(810\) distinct reduced systems. The zero outcomes for those
systems are computational inputs obtained by the graph generators,
local reductions and rank solvers in Sections~\ref{sec:finite}--\ref{sec:coverage}.
The rows alone cannot establish those outcomes.

\paragraph{Degree calculations.}
The generation instructions for the first batch are in
\path{degrees/through17/REPLAY.md}. The script \path{prepare.sh} in
that directory creates a separate working copy, builds nauty and
expands the archived records next to the relevant programs. In
particular, the source directories alone omit some of the stored
witnesses. Run the listed modules in that copy, from the baseline
through the indicated reduced systems, and compare the tables as
specified there. The second batch uses the following two modes.
\begin{verbatim}
bash degrees/through19/repeat.sh logs
bash degrees/through19/repeat.sh all
\end{verbatim}
The first reconstructs and checks the records and controls. The second
also runs graph generation, rank calculations and the separate
large-leg checks. The latter depend on the files unpacked from
\path{records.tar.xz}. Both batches must be accounted for if using
the finite-degree induction. Large regenerations can be performed
module by module. The largest matrices are treated sparsely.

\paragraph{Fixed-loop calculations.}
For a full replay of the fixed-loop certificates, run
\begin{verbatim}
python3 loops/verify.py
\end{verbatim}
The optional arguments \(2,\ldots,9\) select individual loop numbers.
This runner checks the signed maps, the exact implication lists, the
two-color calculation and, for nine loops, the restriction to five
cores and the character bound. The auxiliary searches in
\path{loops/search/} explain how some lists were found. Their
heuristic choices do not enter the proof once the stated implications
have been verified. In particular, the nine-loop result is a spanning
statement. The code does not test all possible odd leg counts one
after another. The polynomial deductions supply the uniformity.

\paragraph{Scope.}
The group-like and parity arguments are independent of any graph
enumeration. The degree bound needs the finite calculations and the
justification of the relations used by each implementation. The
fixed-loop bound has its own census and identities and can be
checked independently of the degree bound. The argument for the
restricted braid problem in the appendix is independent of both
bounds. These are computer-assisted mathematical arguments, without
a formal proof-assistant verification.

\appendix
\section{An auxiliary calculation on closed three-braids}\label{sec:braids}

The degree-seven computation in \path{degrees/through17/elementary/}
illustrates why restricting the singular knots used to test finite type
can change the answer to the orientation question. The following
calculation is independent of the vanishing results for ordinary knots.

\subsection{The restricted filtration}

Let \(V_d^{(3)}\) consist of \(\mathbb Q\)-valued functions on oriented
knot types of braid index at most three for which the alternating sum
over the resolutions of any \(d+1\) double points in a singular
three-braid with knot closure vanishes. All resolutions have the same
permutation. The function must take equal values on all three-braid
representatives of a given oriented knot. Denote the subspace on which
reversal acts by \(-1\) by \(V_d^{(3),-}\). Compare the stratification
result of Birman and Trapp \cite[Theorem~4.4]{BT}, which concerns the
evaluation of ordinary finite-type invariants on closed three-braids.
Here the domain of the alternating-sum tests is part of the definition.

\begin{proposition}\label{prop:three-restricted}
One has
\[
 V_6^{(3),-}=0,\qquad \dim_{\mathbb Q}V_7^{(3),-}=1 .
\]
An explicit generator \(I\) takes the values \(1\) and \(-1\) on
the two orientations of \(8_{17}\). It has no extension of degree
at most seven to ordinary knots.
\end{proposition}

\subsection{An expansion and a twisted cyclic sum}

Write \(a=\sigma_1,\ b=\sigma_2,\ S=ab,\ H=aba\) in \(B_3\). The
presentation in \(S,H\) has the single relation \(S^3=H^2\), as follows
by substituting \(a=S^{-1}H,\ b=H^{-1}S^2\). This common power is
central. Write \(s=(123)\), \(h=(13)\) and let the three letters
\(X,Y,C=-X-Y\) correspond to the pairs \(12,23,13\), respectively.
The action of \(s\) cycles \(X,Y,C\) in that order, and \(h\) interchanges
\(X,Y\). In the crossed product of
\(\mathbb Q\langle X,Y\rangle[[t]]\) with the symmetric group, use
\((F p)(G q)=F\,p(G)\,pq\). Define
\[
 \rho(S)=s,\qquad \rho(H)=\exp(t(X-Y))h.
\]
Both powers in the defining relation have image 1, since \(h(X-Y)=Y-X\).
In particular, \(a,b,a^{-1},b^{-1}\) can be read in this representation
as \(S^2H,HS^2,HS,SH\), respectively.

For a three-braid \(\gamma\) with knot closure, the permutation is either
\(s\) or \(s^{-1}\). In the latter case conjugate the image by \(h\).
Write the result as \(F(\gamma)s\). Let \(\operatorname{rev}\gamma\)
be the reversed word with the signs of its letters preserved. Turning
the braid end for end and restoring the downward orientation shows
that its closure represents \(r\widehat\gamma\), up to a simultaneous
interchange of the generators by conjugation. For words of length
\(n>0\) set
\[
 T(xw)=w\,s(x),\qquad L_n=\sum_{j=0}^{3n-1}T^j,\qquad
 D_n(\gamma)=n!\,L_n[t^n]\big(F(\gamma)-F(\operatorname{rev}\gamma)\big).
\]
Here \(x\) is a single letter. The identities \(T^n=s\) on words
and \(T^{3n}=1\) give \(L_nT=L_n\). In particular
\(L_n(UV)=L_n(Vs(U))\) for homogeneous words of combined length \(n\).
Applying this identity coefficient by coefficient removes conjugation
by any invertible pure series \(U\), which sends \(F\) to \(UFs(U^{-1})\).
After normalization of both permutations, the permutation part of any
conjugator belongs to the centralizer \(\langle s\rangle\). Its action
is removed by \(L_nT^n=L_n\). Reversal carries conjugates to conjugates,
so each \(D_n\) is well defined on conjugacy classes.

For a word \(w\), use \([w]\) for coefficient extraction. Define
\begin{equation}\label{eq:three-formula}
 I(\widehat\gamma)=
 \frac{21[X^5]D_5(\gamma)-2[X^2Y^2X^3]D_7(\gamma)}
      {44\,089\,920}.
\end{equation}
The formula changes sign under reversal. Each difference of crossing
resolutions has zero constant term in \(t\), since the two permutations
agree. The same holds for the reversed resolutions, so eight such
differences annihilate \eqref{eq:three-formula}. For the orientation
fixed by \(\beta=a^{-2}ba^{-1}ba^{-1}b^2\) one finds
\[
 [X^5]D_5(\beta)=58\,320,\qquad
 [X^2Y^2X^3]D_7(\beta)=-21\,432\,600 .
\]
This gives \(I(\widehat\beta)=1\). To reproduce the integer arithmetic,
start with \(U_0=1,\ U_j=0\) for \(1\leq j\leq7\), where \(U_j\)
is \(j!\) times the current coefficient of \(t^j\). Each \(H\)
contributes a direction \(v=p(X-Y)\) for the current permutation \(p\).
Right multiplication by \(\exp(tv)\) updates the coefficients in
descending order by
\[
 U_j\ \longleftarrow\
 \sum_{\ell=0}^j\binom{j}{\ell} U_{j-\ell}v^\ell .
\]
Update the permutation after each letter and perform the final
normalization by \(h\) when necessary. The array indices of the two
target words under \(X=0,\ Y=1\), read as binary strings, are 0 and 24.

\subsection{Descent to oriented knot types}

By the classification of Birman and Menasco \cite[Theorems~1 and~2]{BM},
a three-braid with closure of braid index less than three is conjugate
to \(a^k b^{\pm1}\), which is conjugate to its reversed word. All
\(D_n\) vanish there. At braid index three, the only ambiguity beyond
conjugation is a flype. Up to cyclic permutation its two words have
the form
\[
 \gamma(p,q,v,e)=a^p b^v a^q b^e,\qquad
 \gamma(q,p,v,e)=a^q b^v a^p b^e,\qquad e\in\{1,-1\}.
\]
They are reverses up to cyclic permutation, so an odd invariant must
vanish on every such knot.

For each choice of parities of \(p,q,v\), every degree-\(n\) coordinate
of \(F\) is a polynomial of total degree at most \(n\) in the three
half-exponents. Indeed, writing \(p=2i+\epsilon\), the factor
\(\rho(a^2)^i\) is a power of \(1+O(t)\). Its expansion modulo
\(t^{n+1}\) uses only \(\binom{i}{j}\) with \(j\leq n\), also for
negative \(i\). The coefficient of order \(j\) has degree at most
\(j\), so the total bound survives multiplication. The final
permutation depends only on the parities.

The knot condition on \((p,q,v)\bmod 2\) gives precisely \(111,100,010\)
by multiplying the three-strand transpositions. For either sign of
\(e\), write the chosen triple of residues as
\((\epsilon_1,\epsilon_2,\epsilon_3)\). Use
\[
 (p,q,v)=(b_i+\epsilon_1,b_j+\epsilon_2,b_k+\epsilon_3),\quad
 (b_0,\ldots,b_7)=(0,2,-2,4,-4,6,-6,8),\quad i+j+k\leq7 .
\]
There are \(\binom{10}{3}=120\) triples of nonnegative indices.
For the shifted variables obtained by subtracting the residues, the
products of the univariate Newton polynomials
\(\prod_{\ell<i}(x-b_\ell)\) form a triangular evaluation matrix on
this set, with nonzero diagonal. The integer recurrence above gives
\(21[X^5]D_5=2[X^2Y^2X^3]D_7\) at all \(6\cdot120\) nodes
(\path{elementary_check.py}). This proves the identity throughout each
parity class. Thus \eqref{eq:three-formula} descends to an element of
\(V_7^{(3),-}\).

An additional check in \path{order7.py} takes \(v=z-1,\ e=1\) and
odd \(p,q\) with even \(z\). It recovers
\[
 [X^5]D_5=-\frac{3645}{8}(p-q)(p-1)(q-1)z(z-2).
\]
Both sides are alternating in \(p,q\). On the Newton simplex with
the same odd nodes \(1,-1,3,-3,5,-5,7,-7\) for these two coordinates
and the even nodes above for \(z\), this leaves only the 50 nodes with
\(i<j\) to check.

\subsection{Exhaustion of the odd coordinates}

We now bound the entire restricted odd space. In \(\mathbb Q[B_3]\)
let \(J\) be the two-sided ideal generated by \(a-a^{-1}, b-b^{-1}\).
It is the kernel of projection to \(\mathbb Q[S_3]\), since imposing
\(a^2=b^2=1\) gives \(S_3\). Write \(P_3\) for the pure braid group
and \(E\) for the augmentation ideal of \(\mathbb Q[P_3]\).
For a lift \(\widetilde p\) of each permutation \(p\),
\[
 J^m=\bigoplus_{p\in S_3} E^m\widetilde p .
\]
Indeed the formula for \(m=1\) follows by summing coefficients on
each coset, and normality of \(P_3\) gives the formula for products.
The spanning products of \(d+1\) resolution differences, with arbitrary
intervening braids, each have a fixed permutation. Restricting to the
two three-cycle cosets gives exactly the alternating-sum tests defining
\(V_d^{(3)}\).

Adjoin a central letter \(z\) of degree one, using a fresh variable
independent of the preceding flype exponents. Replace \(\rho(\gamma)\)
by
\[
 \widetilde\rho(\gamma)=\exp(tz\,w(\gamma))\rho(\gamma),
 \qquad w(\gamma)=\text{exponent sum of }\gamma .
\]
The pure group is generated by \(A=a^2,\ B=b^2,\ Z_{\rm c}=S^3\).
For a direct verification set \(D=ba^2b^{-1}=a^{-1}b^2a\).
Then \(ADB=Z_{\rm c}\). Conjugation by \(a\) sends \(D\) to
\(B\) and \(B\) to \(ADA^{-1}\). Conjugation by \(b\) sends \(A\)
to \(D\) and \(D\) to \(BAB^{-1}\). The generated subgroup is
normal, since it also contains \(a^2,b^2\), and the quotient is
\(S_3\).

The linear terms of the three generators in this expansion are
\(-3X+2z,\ -3Y+2z,\ 6z\), respectively. In \(E^n/E^{n+1}\), words in
\(A-1,B-1\) times powers of \(Z_{\rm c}-1\) of combined length \(n\)
span by generation and centrality. Their degree-\(n\) images form a
basis of \((\mathbb Q\langle X,Y\rangle[z])_n\) by the invertible
linear change just displayed. This proves an isomorphism on each
associated graded piece and, by finite induction, on every truncation.
Multiplication by \(S\) identifies the pure truncation with the coset
of \(s\). Hence every restricted invariant of order at most \(d\) is a
linear functional on this expansion through degree \(d\), once we use
conjugation to choose the coset of \(s\).

Pure conjugation imposes precisely the linear span of twisted
commutators \(UV-Vs(U)\). Indeed \(p\gamma p^{-1}-\gamma\) is a
commutator with \(p\) pure, and \(p\eta-\eta p\) is the conjugation
difference of \(\eta p\) by \(p\). The truncation isomorphism allows
arbitrary series in these relations. Since the central letter is fixed,
in each power of \(z\) the quotient is by \(1-T\). Averaging by
\(L_n/(3n)\) identifies it with the fixed space of \(T\).

Let \(R\) reverse words in \(X,Y\) and interchange \(X,Y\), fixing
\(z\). To check reversal, first apply the anti-automorphism that
reverses monomials and sends permutations to their inverses, then
conjugate by \(h\). This fixes the images of both \(S,H\), just as
\(\gamma\mapsto H(\operatorname{rev}\gamma)H^{-1}\) fixes \(S,H\).
On \(Fs\) the result is \(sR(F)\), whose coefficient part agrees with
\(R(F)\) after cyclic averaging. Thus \(R\) realizes reversal on the
quotient. The identity \(RTR=T^{-1}\) makes \(R\) commute with the
averaging projector.

For \(b=\gcd(n,j)\), the positional permutation of \(T^j\) has \(b\)
cycles and each accumulates \(s^{j/b}\). Hence
\[
 \operatorname{tr}(T^j)=(\operatorname{tr}s^{j/b})^b,\qquad
 \operatorname{tr}s^k=
 \begin{cases}2&3\mid k,\\-1&3\nmid k.\end{cases}
\]
A fixed position of \(RT^j\) contributes the trace of a transposition,
which is zero on the two-dimensional letter space. In the absence of
fixed positions, each paired orbit contributes 2 because
\((RT^j)^2=1\). When \(n\) is odd every reflection has a fixed
position. When \(n\) is even exactly half have none. Writing
\(t_n=\sum_{j=0}^{3n-1}\operatorname{tr}(T^j)\) and
\(r_n=\sum_{j=0}^{3n-1}\operatorname{tr}(RT^j)\), we obtain
\[
\begin{array}{c|rrrrrrr}
 n&1&2&3&4&5&6&7\\ \hline
 t_n&0&6&0&24&30&72&126\\
 r_n&0&6&0&24&0&72&0\\
 (t_n-r_n)/(6n)&0&0&0&0&1&0&3
\end{array}
\]
The last row is the rank of the odd projector on the cyclic quotient.
The term with no \(X,Y\) letters is fixed by reversal. Allowing powers
of \(z\) therefore leaves at most six odd coordinates through degree
seven, and at most two through degree six.

\subsection{A minor and the flype constraints}

Put \(x=[X^5]D_5\) and take the six coordinates
\[
 x,\quad wx,\quad w^2x,\quad [X^7]D_7,\quad
 [X^5YX]D_7,\quad [X^2Y^2X^3]D_7 .
\]
Divide them respectively by
\(58\,320,\ 349\,920,\ 699\,840,\ 1\,224\,720,\ 612\,360,\ 612\,360\).
The recurrence gives the matrix below. A triple represents
\(\gamma(p,q,z-1,1)\).
\[
\begin{array}{c|rrrrrr}
(p,q,z)&1&2&3&4&5&6\\ \hline
 (-1,3,-2)&-1&0&0&-7&7&-1\\
 (-1,-3,-2)&-1&1&-3&-7&7&-1\\
 (-1,3,4)&-1&-1&-3&-7&7&-1\\
 (-1,3,-4)&-3&1&-1&-39&57&-3\\
 (-1,-3,4)&-1&0&0&-7&43&-1\\
 \beta&1&0&0&7&-43&-35
\end{array}
\qquad \det=139\,968 .
\]
Thus these coordinates are independent before imposing the flype
conditions and attain the upper bound. Every odd invariant of knot
types annihilates the first five rows. Their common annihilator is a
line, already attained by \(I\). The upper left \(2\times2\) minor
is nonzero, eliminating both coordinates available through degree six.
This proves the dimension claims in Proposition~\ref{prop:three-restricted}.

\subsection{An explicit obstruction from ordinary chord diagrams}

Let \(W=AABABCC\) now denote a string of horizontal chords on pairs
\(12,23,13\), with \(A,B,C\) respectively denoting those pairs.
Realize the seven differences in order by
\(a^2-1,\ b^2-1,\ b(a^2-1)b^{-1}\), as specified by \(W\), and append
the braid \(S\). Each difference has the form of a single crossing
resolution difference times fixed braids. In the original expansion
without \(z\), the linear terms are \(-3X,-3Y,-3C\). Hence only
degree seven contributes to the alternating sum of
\eqref{eq:three-formula}. With \(A=X,\ B=Y,\ C=-X-Y\), one has
\[
 [X^2Y^2X^3]L_7(W-RW)=-2 .
\]
Indeed, in each of the two cyclic sums only \(T^{12}\) contributes,
with words \(AACCACA\) and \(CCBBCAC\), giving \(-1\) and \(1\).
The alternating sum of \(I\) is therefore
\[
 \frac{-2\cdot 7!\cdot(-3)^7\cdot(-2)}{44\,089\,920}=-1 .
\]

An ordinary extension of degree at most seven could be made odd by
taking half its difference with its reverse. Its symbol would then
be a reversal-odd functional on ordinary chord diagrams satisfying
the one-term and four-term relations \cite{CDM}. Label the chords of
\(W\) in order by \(\mathtt{a},\ldots,\mathtt{g}\). In the permutation
convention used above the closure follows strands \(1,3,2\), giving
the cyclic word \(\mathtt{abdfgcefgabcde}\). Write \(E_0\) for its
symbol value.

The table displays three four-term tests. In the word \(u\) insert
the moving letter \(y\) immediately before and after the first
occurrence of \(x\), then before and after its second occurrence.
The four resulting values, \emph{before} applying the signs
\((+,-,+,-)\), are shown at right.
\[
\begin{array}{c|cc|rrrr}
 u&x&y&1&2&3&4\\ \hline
 \mathtt{abcdabefcgdef}&\mathtt a&\mathtt g&E_0&-E_1&E_2&E_1\\
 \mathtt{abdeabfgcedfg}&\mathtt d&\mathtt c&E_2&0&-E_3&0\\
 \mathtt{bacdefbgefcdg}&\mathtt b&\mathtt a&E_3&0&0&0
\end{array}
\]
Here \(E_1,E_2,E_3\) are the values in positions \((1,4),(1,3),(3,1)\).
For a direct check, replace each endpoint in a cyclic word by its
forward distance modulo 14 to the other endpoint of its chord.
Taking the least cyclic rotation removes the base point and the chord
labels. Comparing with the same encoding of the reversed word
determines the sign. A reversal-symmetric word has value zero, as
does a word with distance 1 by the one-term relation.
The resulting equations are
\(E_0+E_2=0,\ E_2-E_3=0,\ E_3=0\).
Thus \(E_0=0\), contradicting the alternating sum \(-1\).
This completes the proof of Proposition~\ref{prop:three-restricted}.

The scripts \path{order7.py}, \path{elementary_check.py} and
\path{obstruction7.py} verify the minor and trace dimensions, the
flype interpolation and the chord calculations, respectively. The
symbol argument by itself only excludes extensions through degree
seven. Any extension of higher degree would still have to distinguish
the orientations of \(8_{17}\) and is therefore subject to the bounds
proved in the main text.

\phantomsection
\section*{Use of artificial intelligence}
\addcontentsline{toc}{section}{Use of artificial intelligence}
The author used GPT-6.2 Astra and GPT-6.3 Astra to compute invariants,
explore alternative formulations of the problem and prepare the figures.
These systems also assisted in drafting the English text.
The author has checked all computations.

\end{document}